\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Every even integer greater than 2 is a prime plus a product of at most 18 primes}, pdfauthor={Wren Aquila}}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{corollary*}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}

\DeclareMathOperator{\li}{li}

\title{Every even integer greater than 2 is a prime plus a product of at most 18 primes}
\author{Wren Aquila}
\email{wren.aquila7@gmail.com}
\date{Version 2, 5 December 2026 (version 1: 10 November 2026)}

\begin{document}

\begin{abstract}
We prove that every even integer $N \ge 4$ can be written as $N = p + \eta$ with $p$ prime and $\eta \ge 2$ a product of at most $18$ primes,
counted with multiplicity. The best previously stated values we have located are $395$ unconditionally, due to Johnston and Starichkova (revising the $369$ of
the first two arXiv versions of their paper), and $16$ under the generalised Riemann hypothesis, due to Johnston.
Assuming that no Dirichlet $L$-function vanishes in the half-plane $\operatorname{Re} s > 7/8$, the same holds with at most $14$ primes, and
under the generalised Riemann hypothesis for Dirichlet $L$-functions with at most $9$.
L.~Alp\"oge has announced a proof of the generalised Riemann hypothesis for Dirichlet $L$-functions, formalised in Lean; if it stands,
the bound $9$ holds unconditionally. After the first version of this paper, a public repository stated the bound $4$ \cite{Visio}, and public
preprints stated the bound $2$ \cite{LiShen,Yu,Liu}, all with proofs that use the generalised Riemann hypothesis for Dirichlet $L$-functions.
Our improvement comes from counting rather than bounding: an explicit lower bound
for the number of primes $p$ with $N - p$ free of small primes is played against explicit Hardy--Ramanujan-type upper bounds for the
integers with many prime factors, both in the range below the sieve threshold and inside the sieved sets. These upper bounds weight by
Chebyshev's identity $\log n = \sum_{d \mid n} \Lambda(d)$, use the exact power-series coefficients of a majorant of a finite Euler product and the Mertens
density of rough primes, and pre-sieve modulo $1155$, so that the integers to be excluded inherit the residue classes of the primes that
produce them. All numerical steps are certified in interval or ball arithmetic, except some discrete convolutions with nonnegative
terms, which are evaluated in binary64 under an explicit rounding-error bound and were also recomputed independently in ball arithmetic.
\end{abstract}
\maketitle

\section{Introduction}

In 1948 R\'enyi \cite{Renyi} proved that there is a constant $K$ such that every even integer $N \ge 4$ is the sum of a prime and a number
with at most $K$ prime factors. For large $N$ Chen \cite{Chen} showed that one may take $K = 2$, but Chen's and R\'enyi's arguments are
ineffective. An explicit version of Chen's theorem, for $N > \exp(\exp(32.7))$, was obtained by Bordignon, Johnston and Starichkova
\cite{BJS} (R.~Chen \cite{RQChen} has revised its final numerical argument), and Johnston and Starichkova \cite[Theorem~1.3]{JS} then stated that every even $N \ge 4$ is $p + \eta$ with
$\Omega(\eta) \le 395$, where $\Omega$ counts prime factors with multiplicity; arXiv versions v1 and v2 of \cite{JS} had stated $369$,
the value quoted in \cite{HJ}. Under the generalised Riemann hypothesis they obtained $31$, and Johnston's thesis
\cite{Johnston} improved this to $16$. After version~1 of this paper, a public repository \cite{Visio}, posted on 25--26 November 2026
and unrefereed, stated that under the generalised Riemann hypothesis for Dirichlet $L$-functions every even $N \ge 4$ is $p + \eta$
with $p$ prime, $\eta \ge 1$ and $\Omega(\eta) \le 4$. A preprint by Li and Shen \cite{LiShen}, posted on 27 November 2026 and also
unrefereed, stated that every even $N \ge 4$ is $p + \eta$ with $p$ prime and $\eta$ either a prime or a product of two distinct primes;
its proof uses the generalised Riemann hypothesis for Dirichlet $L$-functions, which it takes from \cite{Alpoge}. A later preprint
by the same authors \cite{LiShenB} treats the range $42.83 \le \log N \le 4600$ of that proof with a single choice of sieve weights
and states the same conclusion, again taking the generalised Riemann hypothesis from \cite{Alpoge}. A preprint by Yu
\cite{Yu}, posted on 29 November 2026, stated the same, and its proof also takes that hypothesis from \cite{Alpoge}. A preprint by Luo
and Song \cite{LuoSong}, posted on 30 November 2026, stated under that hypothesis that every even $N \ge 4 \cdot 10^{18}$ is $p + \eta$
with $p$ prime, $\eta \ge 1$ and $\Omega(\eta) \le 2$. With the verification \cite{OSHP} as a further hypothesis, it stated the same for
every even $N \ge 4$. A preprint by Liu \cite{Liu}, posted on 1 December 2026, stated under the generalised Riemann hypothesis for Dirichlet $L$-functions that every even $N \ge 4$
is $p + \eta$ with $p$ prime, $\eta \ge 2$ and $\Omega(\eta) \le 2$. Building on \cite{LiShen}, a preprint by Guo, Li, Luo, Shen and Yan
\cite{GLLSY}, posted on 2 December 2026, stated that every even $N \ge 4$ is $p + \eta$ with $p$ prime and $\eta$ either a prime or a
product $rq$ of primes with $r \le q^{2499/2500}$, and its proof also uses that hypothesis.

\begin{theorem}\label{thm:A}
Every even integer $N \ge 4$ can be written as $N = p + \eta$, where $p$ is prime and $\eta \ge 2$ satisfies $\Omega(\eta) \le 18$.
\end{theorem}

\begin{theorem}\label{thm:B}
Assume that no Dirichlet $L$-function has a zero in $\operatorname{Re} s > 7/8$. Then every even integer $N \ge 4$ can be written as
$N = p + \eta$ with $p$ prime, $\eta \ge 2$ and $\Omega(\eta) \le 14$.
\end{theorem}

\begin{theorem}\label{cor:GRH}
Assume the generalised Riemann hypothesis for Dirichlet $L$-functions: every nontrivial zero of every Dirichlet $L$-function,
$\zeta(s)$ included, has real part $1/2$. Then every even $N \ge 4$ is $p + \eta$ with $p$ prime, $\eta \ge 2$ and $\Omega(\eta) \le 9$.
\end{theorem}

\subsection*{Where the old bound came from}
In arXiv v3 of \cite{JS}, the proof of Theorem 1.3 combines a large-range sieve producing at most $39$ prime factors with the
small-range result of Hathi and Johnston \cite{HJ} ($N = p + \eta$ with $\eta$ squarefree and coprime to $2 \cdot 3 \cdots 13$). At its
stated threshold $X_2 = \exp(e^{7.9})$, the latter argument gives $395$ by counting consecutive primes starting at $17$. Here we apply
\cite[Theorem 4.2]{JS} only for $N \ge X_2' = \exp(2736.86)$, where Appendix~\ref{app:js} verifies all its hypotheses. Our counting
bounds improve both ranges.

\subsection*{The method}
For $N$ below the sieve threshold we count primes $p \le N - 2$ with $N - p$ coprime to $1155$, using a single modulus of the explicit prime
number theorem for progressions of Bennett, Martin, O'Bryant and Rechnitzer \cite{BMOR18}. Against this we bound the number of integers
$n \le N$ coprime to $2310$ with $\Omega(n) > K$, by a Hardy--Ramanujan-type count \cite{HR}: Chebyshev's identity
$\log n = \sum_{d \mid n} \Lambda(d) = \sum_{p^a \parallel n} a \log p$, combined with a bound for $\theta$ as in Hardy and Wright
\cite[\S22.18]{HW}, followed by the exact coefficients of $\exp(zS'(X) + C_{11}(z))$, which majorises the finite Euler product
$\prod_{13 \le p \le N} (1 - z/p)^{-1}$ coefficientwise for $N \le X$, in place of Rankin's trick \cite{Rankin} (Lemmas~\ref{lem:Rstar}
and~\ref{lem:C3}). For $N \ge e^{1800}$ we apply the weighting to the squarefree part of $n$ only. An integer $n = N - P$ that is to be
excluded inherits the residue class of $P$ modulo $1155$, so in $n = p n'$ the prime $p$ lies in as many reduced classes as the primes we
count, and the class factor cancels (Lemma~\ref{lem:C4}).

Above the threshold we count inside the set sifted by Johnston and Starichkova: their lower bound for the number of $p$ with $N - p$ free of
primes below $N^{1/40}$, with the coefficient re-evaluated in Appendix~\ref{app:js}, is compared with the number of $N^{1/40}$-rough
integers with many prime factors. The same weighting reduces this to reciprocal sums over rough cofactors. In logarithmic units these are
bounded by products of the measure $\eps\,\delta_1 + \mathbf 1_{[1,\infty)}(u)\,du/u$, which keeps the Mertens density of the rough primes
(Lemmas~\ref{lem:Fp} and~\ref{lem:R3}), and the pre-sieve modulo $1155$ lowers the count again (Lemma~\ref{lem:P}).
Theorem~\ref{thm:B} replaces the sieve above the threshold by the explicit linear sieve of Bordignon, Johnston and Starichkova \cite[Theorem~6]{BJS}, in the form of
\cite[Theorem~2.1]{Johnston} (proved here for a single density in Appendix~\ref{app:sieve}), with the remainder controlled
by an explicit form of the prime number theorem for characters under the $7/8$ hypothesis, and uses the same counting inside the sieved set.
Theorem~\ref{cor:GRH} pre-sieves to larger moduli below $e^{73}$, using a prime number theorem for progressions under GRH
\cite{BSGRH}, counts inside Johnston's GRH sieve \cite[Proposition~4.18]{Johnston} up to $\exp(7.7 \cdot 10^6)$, and uses the same
sieve with $N^{1/10}$ in place of $N^{1/11}$ beyond (\S\ref{sec:grhinputs}).

\subsection*{Credits and prior art}
None of the counting devices is new. Appendix~\ref{app:sieve} uses the Rosser--Iwaniec weights \cite[Theorem~9.3]{Nathanson} with
random labels in place of the logarithms of the primes, and averages over the labels so that the product hypothesis is needed at $z$
only. A preprint of Li and Shen \cite[\S3.1]{LiShen} averages Rosser weights over independent random labels of the same form, as do their later preprint \cite[\S2.1]{LiShenB}, the preprint by Liu \cite[\S4.1]{Liu} and the preprint by Guo, Li, Luo, Shen and Yan \cite[proof of Lemma~3.5]{GLLSY}.
Johnston's thesis \cite[\S6.2, after Question 6.2]{Johnston} already suggests that, for $N \le \exp(73)$ under
GRH, the few $\eta = N - p$ with exactly $16$ prime factors could be ``carefully excluded'' from the representation function to reach $15$;
we implement this idea systematically and unconditionally.

The good-count template, a log-weighted representation function fed by \cite{BMOR18}, is that of Hathi and Johnston \cite{HJ}; its
restriction $(N - p, 1155) = 1$ is their coprimality condition $(n - p, k) = 1$ with $k = 1155$, a pre-sieve. Recent explicit work on sums of
two almost primes pre-sieves by $3$ (an arXiv preprint \cite{Campbell}) and by $3$ and $5$ (a deposit, not peer reviewed
\cite{deMorais}); Fan's explicit estimates for rough numbers pre-sieve by $2$, $3$ and $5$ \cite[\S2]{FanRough}. Lemmas~\ref{lem:C4}
and~\ref{lem:P} pre-sieve the count of the integers to be excluded as well; the analogy is with Chen's switching, but the step here is
elementary.

The weighting $\log n = \sum_{d \mid n} \Lambda(d)$ is Chebyshev's identity. Landau's count of integers by their number of prime factors
\cite[vol.~I, \S56]{Landau} brings in $\theta$ through a lemma on sums $\sum_{p \le x} F(p, x)$ and weights each product by its number of
prime factors: it counts the solutions of $pQ \le x$, with $Q$ squarefree with a fixed number of prime factors, in two ways
\cite[vol.~I, p.~208]{Landau}. The logarithmic weight, with $\theta$ as the first case of an induction on the number of prime factors, is
the device of the proof of Landau's theorem in Hardy and Wright \cite[\S22.18]{HW}, which their notes attribute to Wright (1954); the
lemmas of Hardy and Ramanujan \cite{HR} do not use it: they count each integer with $k \ge 2$ distinct prime factors $k - 1$ times, once
for each prime factor other than the largest \cite[(2.23), (3.14)]{HR}, and similarly with multiplicity \cite[(4.23)]{HR}. Pollack \cite[eq.~(3)]{Pollack} states a Hardy--Ramanujan inequality for integers composed entirely of primes from a given
set, rough integers included; it counts $\omega$, and its constants are absolute but not numerical. The power-series identity behind
Lemma~\ref{lem:Rstar}, its recurrence, and the coefficientwise bound for the exponential of a nonnegative series are in Mathar
\cite{Mathar} and Lichtman \cite[Proposition~3.1, (3.3) and Lemma~5.4]{Lichtman}; the closest explicit use in sieve work is Fan's
evaluation of elementary symmetric sums by Newton's identities \cite[\S2]{FanRough}.
The one-dimensional step of Lemma~\ref{lem:Fp} is the explicit partial-summation lemma quoted from Greaves \cite{Greaves} in
\cite[Lemma~20]{BJS} and used in \cite[Lemma~52]{BJS}; the split at $N^{1-\delta}$ is the usual Chebyshev split.
Splitting off the largest prime factor and counting rough cofactors with explicit integrals
appears in the explicit Chen theorem of \cite[Lemma~52]{BJS} (after Nathanson \cite{Nathanson}); explicit Hardy--Ramanujan inequalities that
split off the largest prime are in Bayless, Kinlaw and Klyve \cite{BKK}; Ford \cite{FordHR} combines the largest-prime split with Rankin's
trick for sifted sets; explicit counts of rough products with a fixed number of prime factors are in Loebenberger and N\"usken \cite{LN}.
Fan \cite[Theorem~1.1]{Fan} gives a weighted Hardy--Ramanujan inequality for sifted sets, including factor counts with multiplicity; its
constants are not supplied numerically. The idea of counting the distribution of $\omega$ over shifted primes goes back to Erd\H{o}s
\cite{Erdos35}. What is new here is the specialised explicit form of these bounds and the numerical results. Platt and Trudgian
\cite[\S5]{PT} note that their results on zeros of quadratic Dirichlet $L$-functions would improve explicit results of this type, including
those of \cite{JS}.

\subsection*{Related large-range results}
Recent public drafts give Chen-type results for very large $N$: under the hypothesis of Theorem~\ref{thm:B}, every even
$N \ge \exp(51046)$ is $p + P_2$, and under GRH every even $N \ge \exp(24274)$ \cite{c249}; under GRH and published inputs of Bordignon and
Starichkova \cite{BSGRH}, every even $N \ge \exp(\exp(13.375))$ \cite{Hubbard}. They do not bridge to the range of numerical verification, and our
proofs do not use them. Separately, a recent manuscript \cite{QRH} claims that no Dirichlet $L$-function vanishes in
$\operatorname{Re} s > 7/8$, and on 20 November 2026 Alp\"oge announced a proof, formalised in Lean, of the generalised Riemann
hypothesis for Dirichlet $L$-functions \cite{Alpoge}, which implies it. We do not use either claim: Theorems~\ref{thm:B}
and~\ref{cor:GRH} are stated under their hypotheses. If the second claim holds, the conclusions of both theorems hold unconditionally;
if only the first holds, that of Theorem~\ref{thm:B} does.

\subsection*{Certification}
Every inequality whose truth depends on a numerical evaluation was checked in interval or ball arithmetic. The certificates of record
make one exception: the discrete convolutions that bound the integrals $J_m$ of Lemma~\ref{lem:Fp}, whose terms are nonnegative, are
evaluated in binary64 under an explicit bound on the rounding error; an independent audit recomputed them in ball arithmetic.
\S\ref{sec:numerics} says which implementation certifies which step. The scripts, their parameter files and outputs form the supplement.

\subsection*{Changes in version 2}
Version~1 used the linear sieve \cite[Theorem~6]{BJS}, also in the form of \cite[Theorem~2.1]{Johnston}, with constants from
\cite[Table~1]{BJS}: in the proof of Theorem~\ref{thm:B}, in (I4$'$) through \cite[proof of Theorem~1.3]{JS}, in (I7) through
\cite[Proposition~4.18]{Johnston}, and, with an earlier version of the table, in (I8) through \cite[Corollary~1]{BSGRH}.
R.~Chen \cite{RQChen} found that the recurrence in the proof of \cite[Theorem~6]{BJS} gives constants about $25\%$ larger than that table,
and revised the final numerical argument for \cite[Theorem~3]{BJS}, from which \cite[Corollary~4]{BJS}, our (I5), follows. The induction in the proof of \cite[Lemma~11]{BJS} also uses
the product hypothesis at upper endpoints below $z$, which the theorem does not assume (Appendix~\ref{app:sieve}). Version~2 proves the
sieve bound it needs for a single density, with $27$ in place of both constants (Lemmas~\ref{lem:fixedsieve} and~\ref{lem:shift}). The proof
of Theorem~\ref{thm:B} and the certificates of (I4$'$) (Appendix~\ref{app:js}, with the constant $114$) keep every parameter and numerical
allowance of version~1, and (I7) keeps the parameters of \cite[Proposition~4.18]{Johnston} (\S\ref{sec:grhinputs}); (I8) is proved
directly (\S\ref{sec:grhinputs}); (I5) is taken from \cite[Proposition~2]{RQChen}, for
$N>\exp(\exp(32.72))$, and the certificates for Theorems~\ref{thm:A} and~\ref{thm:B} are extended to $\log N=e^{32.72}$ to meet it.
Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{cor:GRH} are unchanged. Version~2 also adds the corollary after the proof of
Theorem~\ref{cor:GRH}, cites a public repository \cite{Visio} for its bound under GRH and for its independent remark on
\cite[Lemma~11]{BJS}, cites a later preprint \cite{LiShen} for a stronger statement whose proof uses the same hypothesis and for its
averaging over random labels, and cites further preprints \cite{LiShenB,Yu,LuoSong,Liu,GLLSY} with related statements.
The new computations are in \texttt{anc/erratum/}, \texttt{anc/sieve/}
and \texttt{anc/v2/}.
\section{Notation and inputs}\label{sec:inputs}

We use $p$ for primes and $q$ for a modulus, except where $q$ is explicitly a prime divisor. All unqualified logarithms are natural,
and $\log_2 x = (\log x)/(\log 2)$. Further, $\Omega(n)$ and $\omega(n)$ denote the number of prime factors of $n$ with and without multiplicity, $P^+(n)$
and $P^-(n)$ the largest and smallest prime factor of $n > 1$, $\Lambda$ is von Mangoldt's function, and $L = \log N$. We write
$\theta(x) = \sum_{p \le x} \log p$, $\theta(x; q, a)$ for the same sum restricted to $p \equiv a \pmod q$,
$\pi(x; q, a)$ for the number of primes $p \le x$ with $p \equiv a \pmod q$, $\li(x) = \int_0^x dt/\log t$
(principal value), $B = 0.2614972128\ldots$ for Mertens' constant and $c_\theta := 1 + 1/36260$. For even $N$ let
\begin{gather*}
 \cA = \{ N - p : p \le N,\ p \nmid N \},\\
 U_N = 2 e^{-\gamma} \prod_{p > 2} \Bigl(1 - \frac{1}{(p-1)^2}\Bigr) \prod_{\substack{p > 2\\ p \mid N}} \frac{p - 1}{p - 2}
 \ \ge\ U_{\rm low} := 2 e^{-\gamma} \cdot 0.6601618158 .
\end{gather*}
For $z > 1$ let $S(\cA, z)$ be the number of elements of $\cA$ with no prime factor below $z$. A prime dividing $N$ cannot divide $N - p$ when
$p \nmid N$, so these elements are $z$-rough. We use the following inputs and derived bounds.

\begin{itemize}
\item[(I1)] \emph{Goldbach's conjecture holds for all even $4 \le N \le 4 \cdot 10^{18}$} \cite{OSHP}.
\item[(I2)] \cite[Theorem 1.2 with (1.10)--(1.11)]{BMOR18}: for $3 \le q \le 10^4$, $(a, q) = 1$ and $x \ge 8 \cdot 10^9$,
 $\bigl| \theta(x; q, a) - x/\varphi(q) \bigr| < x / (840 \log x)$.
\item[(I3)] Explicit Mertens and Chebyshev bounds of Dusart \cite[Theorem 6.10 and Proposition 5.1]{Dusart}.
 With the function $d(x) := 1/(10 \log^2 x) + 4/(15 \log^3 x)$ one has
 \[
 -d(x) \le \sum_{p \le x} \frac{1}{p} - \log\log x - B \quad (x > 1), \qquad
 \sum_{p \le x} \frac{1}{p} - \log\log x - B \le d(x) \quad (x \ge 10372),
 \]
 and $\theta(x) < c_\theta x$ for $x > 0$.
 We write $D(\ell) := 1/(10\ell^2) + 4/(15\ell^3)$, so that $d(x) = D(\log x)$.
\item[(I4)] We use the parameters of \cite[\S4, proof of Theorem~1.3]{JS},
 $Y_0 = 7.9$, $\alpha_1 = 7$, $\alpha_2 = 2$, $C = 3.98$, $u_0 = 400$, $\delta = 1.3$, $\alpha = 1/4$ and $M = 40$.
 That proof states $S(\cA, N^{1/40}) > 5\, U_N N/\log^2 N$. Theorem~4.2 there assumes $\log\log x_1(X_2) \ge Y_0$ with
 $x_1(N) = N/\log^5 N$. Applied with $X_2 = N$, this holds exactly when $\log N - 5\log\log N \ge e^{7.9}$, that is from
 $\log N = 2736.8551\ldots$ on; the threshold stated with these parameters in the proof of \cite[Theorem 1.3]{JS} (arXiv version v3, 11 April 2025) is
 $X_2 = \exp(e^{7.9})$, which is smaller; we have not consulted the journal version, which may differ at this point. We apply \cite[Theorem 4.2]{JS} only for $N \ge X_2' := \exp(2736.86)$, where all its
 hypotheses hold (Appendix~\ref{app:js}), and only through (I4$'$); the coefficient $5$ above is not used. Commented-out lines of the
 arXiv v3 source record a different admissible tuple, $(Y_0, \alpha_1, \alpha_2, C) = (7.8, 7, 2, 431.57)$, whose sieve output is not
 evaluated here; no error in \cite[Theorem 1.3]{JS} is asserted.
\item[(I4$'$)] For every even $N \ge X_2' = \exp(2736.86)$, $S(\cA, N^{1/40}) > c(L)\, U_N N/\log^2 N$, where $c(L) = 9.8036$ for
 $2736.86 \le L \le 3000$ and $c(L) = 26.218$ for $L \ge 3000$. This is a derived consequence of Johnston--Starichkova,
 \cite[Theorem 4.2]{JS}, applied separately with $X_2 = N$, using the parameters of (I4) and the corrected definition of $a(X_2)$ with
 denominator $\log^\delta N$. This definition is the one supported by the proof of \cite{BJS} imported in case (b); the exponent
 $1 + \delta$ printed in \cite{JS} (arXiv v3), \S2.1, is a misprint. Appendix~\ref{app:js} proves the two coefficients, using interval
 arithmetic on $2736.86 \le \log N \le 3000$ and decreasing majorants for $\log N \ge 3000$, with the sieve bound of
 Appendix~\ref{app:sieve}.
\item[(I5)] Every even $N > \exp(\exp(32.72))$ is the sum of a prime and a squarefree number $\eta > 1$ with at most two prime factors,
 by \cite[Proposition~2]{RQChen} and the deletion of the unit and prime squares in \cite[proof of Corollary~4]{BJS}.
 That proposition corrects the bound for $U_N^{-1}$ in the bilinear remainder of \cite[Theorem~51]{BJS} and the argument at which $\eps_2$
 is evaluated there, replaces $C_1(\eps)$ and $C_2(\eps)$ by $132.6$ and $136.1$ at $\eps = 1.452 \cdot 10^{-7}$, and uses the other lemmas
 of \cite{BJS} as printed. The sieve inequalities with these constants follow from Lemmas~\ref{lem:fixedsieve} and~\ref{lem:shift},
 since $27 < 132.6$: each application of \cite[Theorem~6]{BJS} there has $g_n(p) = 1/(p-1)$ for all $n$, with every sifting prime below
 $10^9$ in $\mathcal Q$, and \cite[Lemma~18]{BJS} gives the product hypothesis. For even $N>X_2=\exp(\exp(32.72))$ we take $X_3=X_2^{1/8}$ and $\delta=1.4767$.
 We charge the remainder bound \cite[(169)]{BJS} for the sets $A_q$ in full and allow for the last partial interval in \cite[(180)]{BJS}.
 The monotone majorants in \texttt{REPRODUCTION\_v2.md}, evaluated at $X_2$ by \texttt{erratum/src/corollary4.py},
 give coefficients of $U_N N/\log^2 N$ exceeding $0.124$ in case (a) and $3.1\cdot10^{-4}$ in case (b).
\end{itemize}

For Theorem~\ref{thm:B} we use in addition the linear sieve bound of Lemma~\ref{lem:fixedsieve} (Appendix~\ref{app:sieve}),
the lemmas of \cite[Chapter 4 and Appendix A]{Johnston}, and an
explicit bound for $\psi(t, \chi)$ under the $7/8$ hypothesis (\S\ref{sec:qrh}). For Theorem~\ref{cor:GRH} we use, under GRH:
\begin{itemize}
\item[(I6)] \cite[Lemma~3]{BSGRH}, from \cite[Theorem 1]{EHP}: if $3 \le d \le \sqrt{X_2}$ and $X_2 \ge 4 \cdot 10^{18}$, then
 for all real $x \ge X_2$ and all integers $a$ with $(a, d) = 1$, $\bigl| \pi(x; d, a) - \li(x)/\varphi(d) \bigr| \le 0.640 \sqrt x \log x$.
\item[(I7)] \cite[Proposition 4.18]{Johnston}: for even $N \ge e^{73}$ and $z = N^{1/11}$, the set of elements of $\cA$ free of primes below $z$
 has more than $0.146\, U_N N/\log^2 N$ elements. Its proof applies \cite[Theorem~2.1]{Johnston} through (4.37) there;
 \S\ref{sec:grhinputs} derives this bound from (4.37) with Lemma~\ref{lem:fixedsieve} in place of that theorem.
\item[(I8)] Every even $N \ge e^{200}$ is a prime plus an integer $\eta \ge 2$ with $\Omega(\eta) \le 9$, by \S\ref{sec:grhinputs}.
\end{itemize}
\section{The range below the sieve threshold}\label{sec:middle}

Let $\sigma_{11} = \frac12 + \frac13 + \frac15 + \frac17 + \frac1{11}$, and for $X \ge 10372$ put
\[
 S'(X) := \log\log X + B + d(X) - \sigma_{11}, \qquad P_{13}(k) := \sum_{p \ge 13} p^{-k}, \qquad
 C_{11}(z) := \sum_{k \ge 2} \frac{P_{13}(k)}{k} z^k ,
\]
\begin{gather*}
 G_0 := 135 \Bigl( \frac{1}{480} - \frac{1}{840 \log(4 \cdot 10^{18} - 2)} \Bigr) = 0.27749787\ldots, \qquad
 A_a := \sum_{p \ge 13} \frac{a \log p}{p^a} \quad (a \ge 2),\\
 L_{\rm low} := \log(4 \cdot 10^{18}), \qquad R^*_j := [z^j] \exp\bigl( z S'(X) + C_{11}(z) \bigr) \quad (j \ge 0).
\end{gather*}
Here $[z^j]$ denotes the coefficient of $z^j$ in a power series.

\begin{lemma}[Exact coefficients]\label{lem:Rstar}
For $X \ge 10372$, $N \le X$ and $j \ge 0$, $\displaystyle \sum_{\substack{m \le N,\ (m, 2310) = 1\\ \Omega(m) = j}} \frac{1}{m} \le R^*_j$.
\end{lemma}
\begin{proof}
The $m$ in the sum are products of primes in $[13, N]$, so the sum is at most $[z^j] \prod_{13 \le p \le N} (1 - z/p)^{-1}$, the coefficient of
a power series with nonnegative coefficients. Its logarithm is $\sum_{k \ge 1} b_k z^k$ with $b_k = k^{-1}\sum_{13 \le p \le N} p^{-k} \ge 0$.
Here $b_1 \le \sum_{p \le X} 1/p - \sigma_{11} \le S'(X)$ by (I3), since the prime sum increases with $N$ and $X \ge 10372$; and
$b_k \le P_{13}(k)/k$ for $k \ge 2$. The coefficients of $\exp(\sum b_k z^k)$ are polynomials with nonnegative coefficients in the $b_k$, so
they do not decrease when each $b_k$ is replaced by an upper bound.
\end{proof}

\begin{remark}
For any $0 < \tau < 13$ the coefficient $R^*_j$ is at most $\tau^{-j}\exp(\tau S'(X) + C_{11}(\tau))$, a single term of a nonnegative series.
This is Rankin's bound \cite{Rankin}. Keeping the coefficient can give a sharper estimate; no quantitative estimate for the ratio of
these two bounds is used below. The coefficients are
computed exactly from the recurrence $n R^*_n = S'(X) R^*_{n-1} + \sum_{k=2}^{n} P_{13}(k) R^*_{n-k}$, $R^*_0 = 1$, whose terms are
nonnegative.
\end{remark}

\begin{lemma}\label{lem:C3}
Let $X \ge 4 \cdot 10^{18}$, $L_X = \log X$, $k_{\max} = \lfloor L_X / \log 13 \rfloor$, let $0 < \delta < 1$ with $\delta L_{\rm low} \ge 1$,
and let $K \ge 1$ be an integer with
\begin{equation}\label{eq:C3}
 L_{\rm low}\, e^{-\delta L_{\rm low}} + \frac{1}{1 - \delta} \sum_{k = K+1}^{k_{\max}} \Bigl( c_\theta R^*_{k-1} + \sum_{a=2}^{k} A_a R^*_{k-a} \Bigr)
 \ <\ G_0 (1 - 10^{-18}) - 10^{-18}.
\end{equation}
Then every even $N$ with $4 \cdot 10^{18} \le N \le X$ can be written as $N = p + \eta$ with $p$ an odd prime, $\eta \ge 3$ odd, $(\eta, 1155) = 1$ and
$\Omega(\eta) \le K$.
\end{lemma}

\begin{proof}
Fix $N$, put $y = N - 2$ and $L = \log N$.

\emph{Good primes.} Let $\cR$ be the set of residues $b \bmod 1155$ with $(b, 1155) = 1$ and $(N - b, 1155) = 1$. For each prime $q \mid 1155$
the condition allows $q - 1$ residues modulo $q$ if $q \mid N$ and $q - 2$ otherwise, so $|\cR| \ge 1 \cdot 3 \cdot 5 \cdot 9 = 135$.
By (I2) with $q = 1155$ and $x = y \ge 8 \cdot 10^9$, $\theta(y; 1155, b) > y/480 - y/(840 \log y)$ for each $b \in \cR$. Summing and discarding the prime $2$,
\[
 \mathcal G := \sum_{\substack{p \le y,\ p \text{ odd}\\ p \bmod 1155 \in \cR}} \log p\ >\ G_0\, y - \log 2 .
\]
Every such $p$ has $(N - p, 1155) = 1$ and $N - p$ odd.

\emph{Bad primes.} If $p$ is counted in $\mathcal G$ and $\Omega(N - p) > K$, then $n = N - p$ lies in
$E := \{ n \le N : (n, 2310) = 1,\ \Omega(n) > K \}$, and distinct $p$ give distinct $n$. Hence the bad part of $\mathcal G$ is at most $L \cdot |E|$.
At most $N^{1-\delta}$ elements of $E$ are at most $N^{1-\delta}$; they contribute at most $L N^{1-\delta} = N L e^{-\delta L} \le N L_{\rm low} e^{-\delta L_{\rm low}}$,
since $t \mapsto t e^{-\delta t}$ decreases for $t \ge 1/\delta$ and $L \ge L_{\rm low} \ge 1/\delta$. An element $n > N^{1-\delta}$ has
$\log n > (1 - \delta) L$; so with $S_k := \sum \log n$ over $n \le N$, $(n, 2310) = 1$, $\Omega(n) = k$, the remaining contribution is at most
$(1 - \delta)^{-1} \sum_{k > K} S_k$, where $k \le k_{\max}$ since $13^{\Omega(n)} \le n$. By Chebyshev's identity
$\log n = \sum_{p^a \parallel n} a \log p$,
\[
 S_k \le \sum_{a \ge 1} \sum_{p \ge 13} a \log p \cdot \#\bigl\{ n' \le N/p^a : (n', 2310) = 1,\ \Omega(n') = k - a \bigr\}.
\]
For $a = 1$, exchanging the sums gives $\sum_{n'} \theta(N/n') \le c_\theta N \sum_{n'} 1/n'$ over $n' \le N$ coprime to $2310$ with
$\Omega(n') = k - 1$, by (I3); this is at most $c_\theta N R^*_{k-1}$ by Lemma~\ref{lem:Rstar}. For $a \ge 2$, the number of admissible $n'$ is at
most $(N/p^a) \sum 1/n'$ over the same kind of $n'$ with $\Omega(n') = k - a$, so the contribution is at most $N A_a R^*_{k-a}$.

\emph{Conclusion.} The bad part is at most $N$ times the left side of \eqref{eq:C3}, hence less than
$N\bigl(G_0 (1 - 10^{-18}) - 10^{-18}\bigr) \le G_0 y - \log 2$, since $y \ge N(1 - 5 \cdot 10^{-19})$ and $\log 2 < 10^{-18} N$ for
$N \ge 4 \cdot 10^{18}$. So some odd $p \le N - 2$ counted in $\mathcal G$ has $\Omega(N - p) \le K$.
\end{proof}

\begin{lemma}\label{lem:C3num}
With $\delta = 1/5$, condition \eqref{eq:C3} holds for $(X, K) = (e^{1800}, 18)$, $(e^{350}, 14)$ and $(e^{62}, 9)$: the left side is
$< 0.209801$, $< 0.149761$ and $< 0.241386$ respectively, against $G_0(1 - 10^{-18}) - 10^{-18} > 0.2774978$. For $(X, K) = (e^{1800}, 17)$
the left side exceeds $0.5646$.
\end{lemma}
\begin{proof}
Interval computation, \S\ref{sec:numerics}. The last statement is a lower bound for the left side at $\delta = 1/5$; it says nothing about
other values of $\delta$.
\end{proof}

\subsection{Pre-sieving the integers to be excluded}

Put $Y := 8 \cdot 10^9$ and $\eps_Y := 480/(840 \log Y)$.

\begin{lemma}\label{lem:C4}
Let $4 \cdot 10^{18} \le Y_i \le X$ with $L_i := \log Y_i > \log Y$, let $\delta, \delta_2 > 0$ with $\delta + \delta_2 < 1$, $\delta L_i \ge 1$ and
$\delta_2 L_i \ge 2$, let $K \ge 1$ be an integer and $k_{\max} := \lfloor \log X/\log 13 \rfloor$, and put
\[
 W_k := \frac{c_\theta (1 + \log Y) R^*_{k-2} + \sum_{a=2}^{k-1} A_a R^*_{k-1-a}}{L_i - \log Y} .
\]
If
\begin{multline}\label{eq:C4}
 \frac{480}{135}\Bigl[ L_i e^{-\delta L_i} + 2\zeta(3/2) L_i e^{-\delta_2 L_i/2} + \frac{c_\theta}{1 - \delta - \delta_2} \sum_{k=K+1}^{k_{\max}} W_k \Bigr]
 + \frac{1 + \eps_Y}{1 - \delta - \delta_2} \sum_{k=K+1}^{k_{\max}} R^*_{k-1}\\
 <\ \Bigl(1 - \frac{480}{840 \log(4 \cdot 10^{18} - 2)}\Bigr)(1 - 10^{-18}) - \frac{480}{135} \cdot 10^{-18},
\end{multline}
then every even $N$ with $Y_i \le N \le X$ can be written as $N = p + \eta$ with $p$ an odd prime, $\eta \ge 3$ odd, $(\eta, 1155) = 1$ and
$\Omega(\eta) \le K$.
\end{lemma}

\begin{proof}
Fix $N$, $L := \log N \ge L_i$ and $y := N - 2$, and let $\cR$ be as in the proof of Lemma~\ref{lem:C3}. The good primes are the odd primes $P \le y$
with $P \bmod 1155 \in \cR$, and $\mathcal G := \sum_{\rm good} \log P > |\cR| (y/480 - y/(840 \log y)) - \log 2$ by (I2), the term $\log 2$ allowing us to
exclude $P = 2$. Every good complement $N - P$ is odd, at least $3$ and coprime to $1155$. The bad ones have $n := N - P$ with $\Omega(n) \ge K + 1$;
these $n$ are distinct, and the bad part of $\mathcal G$ is at most $L \cdot \# E'$, where $E' := \{ n = N - P : P \text{ good},\ \Omega(n) \ge K + 1 \}$.
We split $E'$ into three parts.

(i) $n \le N^{1-\delta}$: at most $N^{1-\delta}$ elements.

(ii) $n > N^{1-\delta}$ whose squarefull part $s(n)$ exceeds $N^{\delta_2}$: at most $N \sum_{s \text{ squarefull},\, s > N^{\delta_2}} 1/s \le 2\zeta(3/2) N^{1 - \delta_2/2}$
elements. Indeed every squarefull $s$ is $u^2 v^3$ with $v$ squarefree, and $\sum_{u > A} u^{-2} \le 2/A$ for every $A > 0$ (for $A < 1$ use
$\zeta(2) < 2 < 2/A$); hence $\sum_{s > T} 1/s \le \sum_v v^{-3} \cdot 2 \sqrt{v^3/T} \le 2\zeta(3/2) T^{-1/2}$.

(iii) $n > N^{1-\delta}$ with $s(n) \le N^{\delta_2}$. Write $n = s r$ with $r$ squarefree and coprime to $s$; then $\log r > (1 - \delta - \delta_2) L$.
So the number of such $n$ with $\Omega(n) = k$ is at most $\sum \log r/((1 - \delta - \delta_2) L)$, and $\sum \log r$ counts each prime $p$ of $r$
once: $\sum \log r = \sum_{(p, n')} \log p$ over the factorisations $n = p n'$ with $p \parallel n$ and $p \mid r$. For fixed $n'$, which has
$\Omega(n') = k - 1$, is coprime to $2310$ and determines the decomposition, the prime $p$ satisfies $p n' = n \equiv N - b \pmod{1155}$ for some
$b \in \cR$, so $p$ lies in the $|\cR|$ reduced classes $(N - b)\bar{n}' \bmod 1155$. If $N/n' \ge Y$, (I2) gives
\[
 \sum_{\substack{p \le N/n'\\ p \text{ in those classes}}} \log p \ \le\ |\cR| \frac{N/n'}{480} \Bigl( 1 + \frac{480}{840 \log(N/n')} \Bigr)
 \ \le\ \frac{|\cR|}{480} (1 + \eps_Y) \frac{N}{n'} .
\]
If $n' > N/Y$, the sum is at most $\theta(N/n') \le c_\theta N/n'$ by (I3). Hence the part (iii) with $\Omega(n) = k$ contributes at most
$N \bigl[ (|\cR|/480)(1 + \eps_Y) R^*_{k-1} + c_\theta \mathcal W_k \bigr]/((1 - \delta - \delta_2)L)$ elements, where
$\mathcal W_k := \sum 1/n'$ over $N/Y < n' \le N$ with $\Omega(n') = k - 1$ and $(n', 2310) = 1$.

\emph{The window.} For $n' > N/Y$ we have $\log n' > L - \log Y \ge L_i - \log Y$, so $\mathcal W_k \le (L_i - \log Y)^{-1} \sum \log n'/n'$ over the
same $n'$. By Chebyshev's identity again, writing $n' = p^a m$ with $p^a \parallel n'$: for $a = 1$ the prime $p$ runs over
$(N/(Ym), N/m]$, and partial summation with $\theta(t) \le c_\theta t$ gives
$\sum_{A < p \le B} \log p/p \le \theta(B)/B + \int_A^B \theta(t) t^{-2}\, dt \le c_\theta(1 + \log(B/A))$, so this part is at most
$c_\theta (1 + \log Y) R^*_{k-2}$; the terms with $a \ge 2$ contribute at most $\sum_{a \ge 2} A_a R^*_{k-1-a}$. So $\mathcal W_k \le W_k$.

\emph{Assembly.} The bad part of $\mathcal G$ is at most
\[
 L N^{1-\delta} + 2\zeta(3/2) L N^{1 - \delta_2/2} + \frac{N}{1 - \delta - \delta_2} \sum_{k=K+1}^{k_{\max}} \Bigl[ \frac{|\cR|}{480}(1 + \eps_Y) R^*_{k-1} + c_\theta W_k \Bigr],
\]
and $L e^{-\delta L} \le L_i e^{-\delta L_i}$, $L e^{-\delta_2 L/2} \le L_i e^{-\delta_2 L_i/2}$, since these decrease for $L \ge 1/\delta$ and
$L \ge 2/\delta_2$. Divide the upper bound for the bad part and the lower bound for $\mathcal G$ by $N\kappa$, where $\kappa := |\cR|/480 \ge 135/480$. The
terms that do not carry $|\cR|$ acquire a factor $1/\kappa \le 480/135$, and the factor $|\cR|/480$ of the main term cancels. The good side becomes
$(1 - 480/(840 \log y))(y/N) - (\log 2)/(N\kappa)$, which is at least the right side of \eqref{eq:C4} since $y/N \ge 1 - 5 \cdot 10^{-19}$ and
$\log 2 < 10^{-18} N$. So \eqref{eq:C4} implies that some good $P$ has $\Omega(N - P) \le K$.
\end{proof}

\begin{remark}
The gain over Lemma~\ref{lem:C3} is the factor $480/|\cR| \le 480/135$ in the main term: the integers to be excluded are confined to the
residue classes of the primes that produce them.
\end{remark}

\begin{lemma}\label{lem:C4num}
With $Y_i = e^{1800}$, $X = X_2' = \exp(2736.86)$, $\delta = \delta_2 = 0.02$ and $K = 18$, the left side of \eqref{eq:C4} is $< 0.406804$, against a
right side $> 0.986659$.
\end{lemma}
\begin{proof}
Interval computation, \S\ref{sec:numerics}.
\end{proof}
\section{Rough numbers with many prime factors}\label{sec:rough}

\begin{lemma}[The Mertens measure]\label{lem:Fp}
Let $z \ge 2$, $\ell = \log z$, $S(z) := \sup_{x \ge z} \max\bigl(0,\ \sum_{p \le x} 1/p - \log\log x - B\bigr)$ and
$\eps \ge S(z) + D(\ell) + 1/z$; for $z \ge 10372$, (I3) gives $S(z) \le D(\ell)$, and we take $\eps = 2D(\ell) + 1/z$. Let $\nu$ be the measure
$\eps\,\delta_1 + \mathbf 1_{[1,\infty)}(u)\,du/u$ on $[1, \infty)$, where $\delta_1$ is the unit mass at $1$. For integers $j \ge 1$ and real $v$ let
\[
 F_j(v) := \sum_{\substack{p_1, \dots, p_j \ge z\\ p_1 \cdots p_j \le z^v}} \frac{1}{p_1 \cdots p_j} \quad (\text{ordered tuples of primes}),
 \qquad J_m(w) := \int_{\substack{u_1, \dots, u_m \ge 1\\ u_1 + \dots + u_m \le w}} \frac{du_1 \cdots du_m}{u_1 \cdots u_m},
\]
with $J_0(w) = 1$ for $w \ge 0$, $J_0(w) = 0$ for $w < 0$, and $J_m(w) = 0$ for $w < m$. Then
\[
 F_j(v) \le N_j(v) := \nu^{\otimes j}\bigl\{ u \in [1, \infty)^j : u_1 + \dots + u_j \le v \bigr\} = \sum_{i=0}^{j} \binom{j}{i} \eps^i J_{j-i}(v - i).
\]
\end{lemma}

\begin{proof}
Let $\phi(u) := \sum_{z \le p \le z^u} 1/p$ for $u \ge 1$. By the definition of $S(z)$ at $z^u$, the lower bound of (I3) at $z$, and the
possible term $p = z$, $\phi(u) \le \log u + S(z) + D(\ell) + 1/z \le \log u + \eps = \nu([1, u])$. For $j = 1$, $F_1(v) = \phi(v) \le N_1(v)$.
For $j \ge 2$, with $u_p := \log p/\ell$,
\[
 F_j(v) = \sum_{p \ge z} \frac{1}{p} F_{j-1}(v - u_p) \le \int_{[1,\infty)} g\, d\phi, \qquad g(u) := N_{j-1}(v - u),
\]
by induction, where $d\phi$ is the measure with mass $1/p$ at each $u_p$. The function $g$ is nonnegative and nonincreasing, and it vanishes
for $u > v - j + 1$. By the layer-cake formula, $\int g\, d\phi = \int_0^\infty \phi(\{g > t\})\, dt$, and each set $\{g > t\}$ is an initial
segment $[1, u_t)$ or $[1, u_t]$ of $[1, \infty)$. The $d\phi$-measure of an initial segment is at most its $\nu$-measure: for closed segments
this is the bound on $\phi$, and for half-open ones it follows by a limit, since $\nu$ has no atom beyond $1$. Hence
$\int g\, d\phi \le \int g\, d\nu = N_j(v)$. The closed form follows by choosing which $i$ coordinates lie on the atom at $1$.
\end{proof}

\begin{lemma}[A Chebyshev-weighted count of rough integers]\label{lem:R3}
Let $M \ge 2$ be an integer, $N = z^M$ with $z \ge 2$, $\eps$ as in Lemma~\ref{lem:Fp}, $0 < \delta < 1$ and $1 \le k \le M - 1$. Put
$A_a(z) := \sum_{p \ge z} a \log p/p^a$ for $a \ge 2$, $\mu_0 := 1$, $\mu_1 := N_1(M - 1)$, and for $j \ge 2$
\[
 \mu_j := \frac{N_j(M - 1)}{j!} + \frac{\mu_{j-2}}{z - 1} \qquad \text{or, if } \frac{1}{z - 1} \le \eps, \qquad
 \mu_j := \frac{N_j(M - 1)}{j!} + \frac{(M - 1) e^{2\eps}}{z - 1} .
\]
Then
\[
 \#\bigl\{ n \in (N^{1-\delta}, N) : P^-(n) \ge z,\ \Omega(n) = k \bigr\}
 \le \frac{N}{(1 - \delta)\log N} \Bigl[ c_\theta \mu_{k-1} + \sum_{a=2}^{k} A_a(z)\, \mu_{k-a} \Bigr].
\]
\end{lemma}

\begin{proof}
Each counted $n$ has $\log n > (1 - \delta)\log N$, so the count is at most $\sum_n \log n/((1 - \delta)\log N)$, and by Chebyshev's identity
$\sum_n \log n = \sum_n \sum_{p^a \parallel n} a \log p$. For $a = 1$ write $n = p n'$ with $p \nmid n'$; then $n'$ is $z$-rough with
$\Omega(n') = k - 1$ and $n' \le N/z = z^{M-1}$, and $p \le N/n'$, so these terms contribute at most
$\sum_{n'} \theta(N/n') \le c_\theta N \sum_{n'} 1/n'$ by (I3). The terms with $a \ge 2$ contribute at most
$N \sum_{p \ge z} a \log p\, p^{-a} \sum_{n''} 1/n''$ over $z$-rough $n'' \le z^{M-1}$ with $\Omega(n'') = k - a$.

It remains to show that $\sum 1/m$ over $z$-rough $m \le z^{M-1}$ with $\Omega(m) = j$ is at most $\mu_j$. The squarefree $m$ contribute at most
$F_j(M - 1)/j! \le N_j(M - 1)/j!$ by Lemma~\ref{lem:Fp}. A non-squarefree $m$ is $q^2 m''$ for some prime $q \ge z$ and some $z$-rough
$m'' \le z^{M-1}$ with $\Omega(m'') = j - 2$; so these $m$ contribute at most $\sum_{q \ge z} q^{-2}\, \mu_{j-2} \le \mu_{j-2}/(z-1)$, by induction on
$j$. Alternatively, their contribution is at most $\sum_{q \ge z} q^{-2}$ times $\prod_{z \le p \le z^{M-1}} (1 - 1/p)^{-1} \le \exp(\log(M-1) + \eps + 1/(z - 1))$,
by (I3) as in Lemma~\ref{lem:Fp}, and this is at most $(M - 1)e^{2\eps}$ when $1/(z-1) \le \eps$.
\end{proof}

The tails satisfy $A_a(z) \le a\bigl[ \log z/z^a + \log z/((a-1)z^{a-1}) + 1/((a-1)^2 z^{a-1}) \bigr]$, by comparison with the integral over
all integers $n \ge z$.

\begin{lemma}[Pre-sieving modulo $1155$]\label{lem:P}
In the setting of Lemma~\ref{lem:R3}, let $N$ be even and $z \ge 8 \cdot 10^9$, and let $\mathcal B_k$ be the set of the counted $n$ for which
$N - n$ is a prime other than $3$, $5$, $7$ and $11$. Then
\[
 \#\mathcal B_k \le \frac{N}{(1 - \delta)\log N} \Bigl[ \Pi(N)\, G_P \Bigl(1 + \frac{480}{840 \log z}\Bigr) \mu_{k-1} + \sum_{a=2}^{k} A_a(z)\, \mu_{k-a} \Bigr],
\]
where $G_P := 9/32$ and $\Pi(N) := \prod_{q \mid (N, 1155)} (q - 1)/(q - 2)$.
\end{lemma}

\begin{proof}
Let $n \in \mathcal B_k$ and let $q \in \{3, 5, 7, 11\}$. Then $q \nmid n$, since $n$ is $z$-rough, and $q \nmid N - n$, since $N - n$ is a prime
other than $q$. So $n$ avoids the class $0$ and the class of $N$ modulo $q$: two classes if $q \nmid N$, one if $q \mid N$. In the terms
$a = 1$ of the proof of Lemma~\ref{lem:R3}, $n = p n'$ with $n'$ coprime to $1155$, so $p$ lies in one of
$A(N) := \prod_{q \nmid N} (q - 2) \prod_{q \mid N} (q - 1)$ reduced classes modulo $1155$. By (I2) with $q = 1155$ and $x = N/n' \ge z \ge 8 \cdot 10^9$,
the sum of $\theta(x; 1155, b)$ over these classes $b$ is at most $(A(N)/480)\, x\, (1 + 480/(840 \log z))$, and $A(N)/480 = G_P\,\Pi(N)$.
The terms $a \ge 2$ are bounded as before.
\end{proof}

\begin{remark}\label{rem:P}
Lemma~\ref{lem:P} is used inside a comparison between a good count and a bad count. Every good count below has the form
$\ge U_N N m - N r$ with $m > 0$ and $r \ge 0$ ($r = 0$ in Lemma~\ref{lem:S4}; $m = \mathrm{main}/U_{\rm low}$ and $r = \mathrm{rem}$ in
Lemma~\ref{lem:T}), and $U_N \ge U_{\rm low}\, \Pi(N)$. Since $\Pi(N) \ge 1$, every term of the bad count without the factor $\Pi(N)$, and
$N r$, may be multiplied by it; so if the bad count is at most $\Pi(N) N (\Sigma_1 + \Sigma_2)$, where $\Sigma_1$ is the presieved $a = 1$
expression and $\Sigma_2$ collects the other terms, including the at most four excluded $n = N - q$ with $q \in \{3, 5, 7, 11\}$ and the
possible element $1$, then $U_{\rm low} m - r - \Sigma_1 - \Sigma_2 > 0$ implies that the good count exceeds the bad count, whatever
$\Pi(N)$ is. This is a statement about the combined comparison, not a bound for all rough integers.
\end{remark}
\section{The range of the Johnston--Starichkova sieve, and the proof of Theorem~\ref{thm:A}}\label{sec:js}

Put $X_3 := \exp(\exp(32.7))$, $L_0 := 2736.86$, $L_3 := e^{32.7}$ and $z_0 := e^{L_0/40}$.

\begin{lemma}\label{lem:S4}
Let $K \ge 1$ be an integer, and let $\eps$, $\mu_j$ (in either form of Lemma~\ref{lem:R3}) and $A_a$ be evaluated at $z = z_0$, $M = 40$. Put
\[
 \Phi_P := \sum_{k = K+1}^{39} \Bigl[ G_P\Bigl(1 + \frac{480}{840 \log z_0}\Bigr) \mu_{k-1} + \sum_{a=2}^{k} A_a(z_0)\, \mu_{k-a} \Bigr], \qquad G_P = \frac{9}{32}.
\]
For each piece $(L_a, L_b, c) \in \{ (L_0, 3000, 9.8036),\ (3000, L_3, 26.218) \}$ choose $0 < \delta < 1$ with $\delta L_a \ge 2$, and suppose
\begin{equation}\label{eq:S4}
 \frac{L_b\, \Phi_P}{(1 - \delta)\, c\, U_{\rm low}} + \frac{L_a^2 e^{-\delta L_a} + 5 L_b^2 e^{-L_a}}{c\, U_{\rm low}} < 1 .
\end{equation}
Then every even $N$ with $X_2' \le N \le X_3$ is $p + \eta$, where $p$ is prime, $\eta \ge 2$ has no prime factor below $N^{1/40}$, and
$\Omega(\eta) \le K$.
\end{lemma}

\begin{proof}
Fix $N$ in a piece, $L := \log N \in [L_a, L_b]$ and $z := N^{1/40} \ge z_0 > 8 \cdot 10^9$. By (I4$'$), more than $c\, U_N N/L^2$ primes
$p \le N$ with $p \nmid N$ have $N - p$ $z$-rough; the elements $N - p$ are distinct, and at most one of them equals $1$. A $z$-rough $n < z^{40}$
has $\Omega(n) \le 39$. The bad elements, those with $\Omega(N - p) \ge K + 1$, are: at most $N^{1-\delta}$ elements $n \le N^{1-\delta}$; at most
four elements $N - q$ with $q \in \{3, 5, 7, 11\}$; and the elements of the sets $\mathcal B_k$ of Lemma~\ref{lem:P}, $K < k \le 39$. Since
$\eps$, $\mu_j$, $A_a(z)$ and $1/\log z$ decrease as $z$ grows, Lemma~\ref{lem:P} at $z$ is bounded by its value at $z_0$, so
$\sum_k \#\mathcal B_k \le \Pi(N)\, N\Phi_P/((1 - \delta)L)$, after multiplying the terms $a \ge 2$ by $\Pi(N) \ge 1$. As
$U_N \ge U_{\rm low}\Pi(N)$ (Remark~\ref{rem:P}), the number of bad elements plus one is less than the number of good ones as soon as
\[
 \frac{L\, \Phi_P}{(1 - \delta)\, c\, U_{\rm low}} + \frac{L^2 N^{-\delta} + 5 L^2/N}{c\, U_{\rm low}} < 1 .
\]
Here $L\Phi_P \le L_b \Phi_P$; $L^2 e^{-\delta L} \le L_a^2 e^{-\delta L_a}$, since $t^2 e^{-\delta t}$ decreases for $t \ge 2/\delta$; and
$L^2/N \le L_b^2 e^{-L_a}$. So \eqref{eq:S4} gives a good element $\eta = N - p \ne 1$ with $\Omega(\eta) \le K$, and $\eta \ge z \ge 2$.
\end{proof}

\begin{lemma}\label{lem:S4num}
With $K = 18$ and $\delta = 0.01$, the left side of \eqref{eq:S4} is $< 1.34 \cdot 10^{-6}$ on the first piece and $< 0.4481$ on the second.
\end{lemma}
\begin{proof}
Interval computation, \S\ref{sec:numerics}, using the crude form of $\mu_j$ ($1/(z_0 - 1) \le \eps$ holds at $z_0 = e^{68.4\ldots}$) and the conservative replacements described there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $4 \le N \le 4 \cdot 10^{18}$ use (I1). For $4 \cdot 10^{18} \le N \le e^{1800}$ use Lemma~\ref{lem:C3} with $\delta = 1/5$ and $K = 18$
(Lemma~\ref{lem:C3num}). For $e^{1800} \le N \le X_2'$ use Lemma~\ref{lem:C4} with Lemma~\ref{lem:C4num} ($K = 18$). For $X_2' \le N \le X_3$ use
Lemma~\ref{lem:S4} with Lemma~\ref{lem:S4num} ($K = 18$); the two pieces meet at $\log N = 3000$. Lemma~\ref{lem:S4} and its proof
hold verbatim for the piece $(L_a, L_b, c) = (3000, e^{32.72}, 26.218)$, with $X_3$ replaced by $\exp(\exp(32.72))$; for this piece, with
$K = 18$ and $\delta = 0.01$, the left side of \eqref{eq:S4} is below $0.457102$ (logarithmic cells, \S\ref{sec:numerics}). This covers
$X_3 \le N \le \exp(\exp(32.72))$. For larger $N$ use (I5). \qedhere
\end{proof}

\begin{remark}
The stated parameters do not give $K = 17$: at $e^{1800}$, the left side of \eqref{eq:C3} with $\delta = 1/5$ exceeds $0.5646$
(Lemma~\ref{lem:C3num}); at $K = 17$ the computed upper bound in Lemma~\ref{lem:C4} is about $1.07$, and on the second piece of
Lemma~\ref{lem:S4} about $14.3$, so neither is established. These calculations do not prove that every choice of parameters fails, and no
global optimisation is claimed. Lemma~\ref{lem:C3} alone cannot give $K = 18$ up to $X = X_2'$ for any $\delta$: there the sum over $k$ in
\eqref{eq:C3}, before the factor $(1 - \delta)^{-1}$, already exceeds $0.4961 > G_0$ (from the enclosure of the left side at $\delta = 1/5$,
which is $> 0.628287$); this is why Lemma~\ref{lem:C4} is needed.
\end{remark}
\section{The $7/8$ hypothesis: proof of Theorem~\ref{thm:B}}\label{sec:qrh}

Throughout this section assume that no Dirichlet $L$-function has a zero with real part $> 7/8$. By the functional equation, every nontrivial
zero $\rho = \beta + i\gamma$ of a primitive $L(s, \chi)$ then satisfies $1/8 \le \beta \le 7/8$. The hypothesis is used only for
$L(s, \chi)$ with $\chi$ primitive modulo $q > 1$; no zero-free half-plane for $\zeta$ is needed.

\subsection{An explicit prime number theorem for characters}

\begin{proposition}\label{prop:psi}
Let $\chi$ be a primitive character modulo $q > 1$, $t \ge 16$ and $3 \le h \le t$, and put $T' = (t + h)/h$. Then
\begin{multline*}
 |\psi(t, \chi)| \le E(t, h, q) := \frac{2h \log(t+h)}{\log h} + \log(t+h)\Bigl(\frac{0.65 h}{\sqrt t} + \log\log_2(t+h) + 1\Bigr)
 + \frac{h}{2} + \frac32\\ + (t+h)^{7/8} Z_1(q, T') + 4.67\, Z_2(q) + \log(t+h) + 3.1,
\end{multline*}
where, with $a = 0.298$, $b = 4.358$, $c_0 = \log(2\pi e)$ and $N^+(1) = (\log q - c_0)/\pi + a \log q + b$,
\[
\begin{aligned}
 Z_1(q, T') &\le 7 N^+(1) + \tfrac{1}{\pi}\bigl[(\log q - c_0)\log T' + \tfrac12 \log^2 T'\bigr] + (a \log q + b)(1 - 1/T')\\ &\quad + a\bigl(1 - (\log T' + 1)/T'\bigr) + \tfrac{4}{\pi}\bigl(\log(q T') - c_0 + 1\bigr) + 2\bigl(a \log(q T') + a/2 + b\bigr)/T',\\
 Z_2(q) &\le 6.12\, N^+(1) + \tfrac{2}{\pi}(\log q - c_0 + 1) + a \log q + a/2 + b .
\end{aligned}
\]
\end{proposition}

\begin{proof}[Outline]
Smooth $\psi(t, \chi)$ by the ramp weight equal to $1$ on $[2, t]$ and linear on $[t, t+h]$; the difference is bounded by the
Brun--Titchmarsh inequality and the prime powers (the first terms). The explicit formula for the ramp sum runs over all zeros; the trivial zeros
give the last terms; for the nontrivial zeros the transform $W_t$ of the upper ramp satisfies
$|W_t(\rho)| \le (t+h)^{\beta}\min(1/|\rho|, 2T'/(|\rho||\rho+1|))$ with $\beta \le 7/8$ and $|\rho| \ge 1/8$, the fixed lower ramp
contributes at most $4.67/(|\rho||\rho+1|)$ per zero, hence $4.67\,Z_2(q)$ in all, and the zero counts of Bennett, Martin, O'Bryant and
Rechnitzer \cite{BMOR21} bound the resulting sums by $Z_1$ and $Z_2$.
The complete proof is in Appendix~\ref{app:psi}.
\end{proof}

\subsection{Distribution in progressions}

\begin{lemma}\label{lem:Q}
Let $N = e^L$ with $L \ge 300$, $\lambda > 0$, $H := \lambda N^{1/8}/L^3 < N$, and let $3 \le d \le H$ be odd squarefree with $(d, N) = 1$. Then
\[
 \Bigl| \pi(N; d, N) - \frac{\pi(N)}{\varphi(d)} \Bigr| \le \frac{c_E}{L}\Bigl(1 + \frac{32}{7L}\Bigr) N^{7/8} + 3\sqrt N + \frac{2\log H}{\log 3},
\]
where $c_E$ is any upper bound for $E(t, t^{7/8}, q)/t^{7/8}$ over $e^{L/2} \le t \le e^L$ and $1 < q \le H$.
\end{lemma}

\begin{proof}
By orthogonality, $\pi(N; d, N) - \pi(N)/\varphi(d) = -\omega(d)/\varphi(d) + \varphi(d)^{-1} \sum_{\chi \ne \chi_0} \bar\chi(N)\pi(N, \chi)$ with
$\pi(N, \chi) = \sum_{p \le N} \chi(p)$, and $|\pi(N, \chi) - \pi(N, \chi^*)| \le \omega(d)$ for the primitive $\chi^*$ inducing $\chi$;
here $\omega(d) \le \log H/\log 3$. By partial summation, $\pi(N, \chi^*) = \theta(N, \chi^*)/L + \int_2^N \theta(t, \chi^*)\,dt/(t\log^2 t)$
and $|\theta(t, \chi^*)| \le |\psi(t, \chi^*)| + \psi(t) - \theta(t)$. For $t \le \sqrt N$ use $|\theta(t, \chi^*)| \le \theta(t) < t\log 4$ (by (I3)),
contributing less than $(2/\log 2)\sqrt N < 2.885391\sqrt N$. For $t \ge \sqrt N$, Proposition~\ref{prop:psi} with $h = t^{7/8}$ gives
$|\psi(t, \chi^*)| \le c_E t^{7/8}$, and $\int_{\sqrt N}^N t^{-1/8}\,dt/\log^2 t \le (32/(7L^2)) N^{7/8}$. The prime powers contribute at most
$[\log 4\,(1/L + 8/L^2) + (2 + 12/L)e^{-L/6}]\sqrt N < 0.004745\sqrt N$ for $L \ge 300$, using $\psi(t) - \theta(t) = \sum_{k \ge 2}\theta(t^{1/k}) \le \log 4\,(\sqrt t + t^{1/3}\log_2 t)$,
again by (I3).
\end{proof}

\subsection{The sieve}
We use the linear sieve bound of Lemma~\ref{lem:fixedsieve} (Appendix~\ref{app:sieve}) in the setting of Johnston's Chapter 4
\cite{Johnston}: $\cA$ as above, $\cP$ the primes not dividing $N$, $g(d) = 1/\varphi(d)$, $V(z) = \prod_{p < z,\, p \in \cP}(1 - g(p))$, and
$\mathcal Q = \{3, 5, 7, 11\} \cap \cP$, so that $Q \mid 1155$. By \cite[Proposition A.5]{Johnston} the hypothesis of
Lemma~\ref{lem:fixedsieve} holds with $\eps_J = 4.77 \cdot 10^{-3}$ for every $z \ge 694$ (omitting the primes dividing $N$ only decreases the
product, and for $1 < u < 13$ the relevant product equals its value at $u = 13$). By Lemma~\ref{lem:shift} the factor $f(s/(1 + \eps_J))$
in its lower bound is at least $f(s) - 27\eps_J e^2 h(s) = f(s) - 0.12879\, e^2 h(s)$; we use the larger allowance $\Delta := 0.73458$, so
that the computations of \S\ref{sec:numerics} are unchanged. Here $h(s) = e^{-s}$ on $[2, 3]$ and
$h(s) = 3s^{-1}e^{-s}$ for $s \ge 3$ \cite[(2.4)]{Johnston}, so $h(s) \le e^{-s}$ on $[2, 4]$. Thus, as $0.12879 < \Delta$, for $D_s \ge z^2$ and
$s = \log D_s/\log z \in (2, 4]$,
\[
 S(\cA, z) > |\cA|\, V(z)\, \bigl(f(s) - \Delta\, e^{2-s}\bigr) - \sum_{\substack{d \mid P(z)\\ d < 1155 D_s}} |r(d)|,
 \qquad f(s) = \frac{2e^\gamma \log(s - 1)}{s},
\]
with $r(d) = |\cA_d| - |\cA|/\varphi(d)$. We also use $|\cA| > N/\log N$, $V(z) > \frac{U_N}{\log z}\bigl(1 - \frac{1.002 M}{z - 1}\bigr)
\bigl(1 - \frac{1}{2\log^2 z}\bigr)$ for $z = N^{1/M} \ge 285$, $\omega(N) \le 1.3841 \log N/\log\log N$, $\#\{d \le x \text{ odd squarefree}\}
\le 0.45 x$ ($x \ge 25$), and $|r(d)| \le |\pi(N; d, N) - \pi(N)/\varphi(d)| + \omega(N)$ \cite[Lemmas 4.1--4.4 and the proof of Lemma 4.16]{Johnston}.

\begin{lemma}\label{lem:T}
Let $N$ be even with $L = \log N \in [L_1, L_2]$, $L_1 \ge 300$, and fix integers $M \ge 2$ and $K \ge 1$, $0 < \lambda \le 100$ and $0 < \delta < 1$. Put
$z = N^{1/M}$, $H = \lambda N^{1/8}/L^3$, $D_s = H/1155$, $s = \log D_s/\log z$, and let $z_1, s_1$ be the values at $L_1$ and $s_2$ the value at
$L_2$. Suppose $H(L_1) \ge 25$ (then $H < N$, as $\lambda \le 100$ and $L \ge 300$), $z_1 \ge 10372$, $2 < s_1 \le s_2 \le 4$, $F(s_1) := f(s_1) - \Delta\, e^{2 - s_1} > 0$,
$1 - 1.002M/(z_1 - 1) > 0$, and
\[
 \mathrm{main} - \mathrm{rem} - e^{-L_1} - \mathrm{bad} > 0,
\]
where $\mathrm{main} = \frac{U_{\rm low} M}{L_2^2}\bigl(1 - \frac{1.002M}{z_1 - 1}\bigr)\bigl(1 - \frac{M^2}{2L_1^2}\bigr) F(s_1)$,
$\mathrm{rem} = \frac{0.45\lambda}{L_1^3}\bigl[\frac{c_E}{L_1}(1 + \frac{32}{7L_1}) + 3e^{-3L_1/8} + (\frac{2\log H(L_2)}{\log 3}
+ \frac{1.3841 L_2}{\log L_2}) e^{-7L_1/8}\bigr]$ with $c_E$ valid on the whole interval, and
\[
 \mathrm{bad} = e^{-\delta L_1} + \frac{1}{(1 - \delta) L_1} \sum_{k = K+1}^{M-1} \Bigl[ c_\theta \mu_{k-1} + \sum_{a=2}^{k} A_a(z_1)\, \mu_{k-a} \Bigr],
\]
with $\eps$ and the recursive $\mu_j$ of Lemma~\ref{lem:R3} taken at $z = z_1$. Then $N = p + \eta$ with $\eta \ge 2$, $P^-(\eta) \ge z$
and $\Omega(\eta) \le K$. If moreover $z_1 \ge 8 \cdot 10^9$, the same holds with $\mathrm{bad}$ replaced by
\[
 \mathrm{bad}_P = e^{-\delta L_1} + 4 e^{-L_1} + \frac{1}{(1 - \delta) L_1} \sum_{k = K+1}^{M-1} \Bigl[ G_P\Bigl(1 + \frac{480}{840 \log z_1}\Bigr) \mu_{k-1} + \sum_{a=2}^{k} A_a(z_1)\, \mu_{k-a} \Bigr],
 \qquad G_P = \frac{9}{32}.
\]
\end{lemma}

\begin{proof}
The sieve inequality, the lower bounds for $|\cA|$ and $V(z)$, and $h(s) \le e^{-s}$ on $[2, 4]$ give at least $(U_N/U_{\rm low})\,\mathrm{main}\cdot N$
for the main term; Lemma~\ref{lem:Q} and the counting bounds give at most $\mathrm{rem}\cdot N$ for the remainder, since $1155D_s \le H$ and the $d$
are odd squarefree. One sifted element may be $1$, and $1 \le e^{-L_1} N$. A $z$-rough $n < z^M$ has $\Omega(n) \le M - 1$. Those with
$\Omega(n) > K$ number at most $N^{1-\delta}$ with $n \le N^{1-\delta}$, plus, by Lemma~\ref{lem:R3}, at most $N \cdot (\mathrm{bad} - e^{-\delta L_1})$ others,
since every term of the bound decreases as $L$ grows: $1/L \le 1/L_1$, and $\eps$, $\mu_j$ and $A_a(z)$ decrease as $z$ grows. Every factor of
$\mathrm{main}$ and $\mathrm{rem}$ has the stated monotonicity on $[L_1, L_2]$: $s$ increases with $L$ for $\lambda \le 100$, $F$ increases on
$(2, 4]$ and $z$ increases. As $U_N \ge U_{\rm low}$, the first statement follows. For the second, Lemma~\ref{lem:P} bounds the elements with
$\Omega(n) > K$, apart from the at most four $n = N - q$, $q \in \{3, 5, 7, 11\}$, by $\Pi(N)$ times the corresponding expression; with
$U_N \ge U_{\rm low}\Pi(N)$ and $\Pi(N) \ge 1$, the good count exceeds the bad count plus one when $\mathrm{main} - \mathrm{rem} - e^{-L_1} - \mathrm{bad}_P > 0$
(Remark~\ref{rem:P}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For $N \le 4 \cdot 10^{18}$ use (I1); for $4 \cdot 10^{18} \le N \le e^{350}$ use Lemma~\ref{lem:C3} with $\delta = 1/5$ and $K = 14$
(Lemma~\ref{lem:C3num}). For $350 \le \log N \le 51046$ use Lemma~\ref{lem:T} with $K = 14$, $\delta = 0.05$ and $\mathrm{bad}$, on the $501$
intervals of \S\ref{sec:numerics}. For $51046 \le \log N \le 159011874857757$ use Lemma~\ref{lem:T} with
$K = 14$, $\delta = 0.05$ and $\mathrm{bad}_P$, on the $449$ intervals of \S\ref{sec:numerics}, and for
$159011874857757 \le \log N \le 162224127810051$ (the right end exceeds $e^{32.72}$) on one further interval, with $M = 20$ and
$\lambda = 1/10$; there $z_1 \ge e^{51046/32} > 8 \cdot 10^9$. For $N > \exp(\exp(32.72))$ use (I5).
\end{proof}

\begin{remark}
At the allowance $\Delta$ and without Lemma~\ref{lem:P} the top range gives $15$, but $14$ is not established for
$\log N \ge 7.6 \cdot 10^{13}$; with Lemma~\ref{lem:P}, $13$ is not established on $103$ of the $449$ top intervals. Since the parameters are chosen by a search, these statements do not prove that $13$ or
$14$ fails.
\end{remark}
\section{The generalised Riemann hypothesis: proof of Theorem~\ref{cor:GRH}}\label{sec:grh}

Throughout this section assume the generalised Riemann hypothesis (GRH) for Dirichlet $L$-functions: every nontrivial zero of every
Dirichlet $L$-function, $\zeta(s)$ included, has real part $1/2$.

\subsection{Pre-sieving to larger moduli}
For a prime $w \ge 3$ let $q_w := \prod_{3 \le p \le w} p$, $g_w := \prod_{3 \le p \le w} (p - 2)/(p - 1)$, $\sigma_w := \sum_{p \le w} 1/p$, and let
$w^+$ be the least prime above $w$. For $X \ge 10372$ put $S'_w(X) := \log\log X + B + d(X) - \sigma_w$,
\begin{gather*}
 P_w(k) := \sum_{p > w} p^{-k}, \qquad C_w(z) := \sum_{k \ge 2} \frac{P_w(k)}{k} z^k,\\
 R^{(w)}_j := [z^j] \exp\bigl( z S'_w(X) + C_w(z) \bigr), \qquad A^{(w)}_a := \sum_{p > w} \frac{a \log p}{p^a} .
\end{gather*}
For $w = 11$ these are $S'(X)$, $C_{11}$, $R^*_j$ and $A_a$ of \S\ref{sec:middle}.
For $X \ge \max(10372,w)$, Lemma~\ref{lem:Rstar} holds, with the same proof, for
$m$ coprime to $2q_w$, with $\sigma_w$, $P_w(k)$ and $R^{(w)}_j$ in place of $\sigma_{11}$, $P_{13}(k)$ and $R^*_j$.

\begin{lemma}\label{lem:C3GRH}
Assume GRH. Let $w \ge 3$ be prime, $4 \cdot 10^{18} \le Y_{\rm low} \le X$ with $q_w^2 \le Y_{\rm low} - 2$, $L_Y := \log Y_{\rm low}$,
$L_X := \log X$, $k_{\max} := \lfloor L_X/\log w^+ \rfloor$, let $0 < \delta < 1$ with $\delta L_Y \ge 1$, and let $K \ge 1$ be an integer
with
\begin{multline}\label{eq:C3GRH}
 L_Y\, e^{-\delta L_Y} + \frac{1}{1 - \delta} \sum_{k = K+1}^{k_{\max}} \Bigl( c_\theta R^{(w)}_{k-1} + \sum_{a=2}^{k} A^{(w)}_a R^{(w)}_{k-a} \Bigr)\\
 <\ g_w \bigl(1 - 4e^{-L_Y}\bigr) - 1.01 \cdot 0.64\, \varphi(q_w)\, L_Y^2 e^{-L_Y/2} - L_Y e^{-L_Y} - 10^{-12}.
\end{multline}
Then every even $N$ with $Y_{\rm low} \le N \le X$ and $N > 4 \cdot 10^{18}$ is $p + \eta$ with $p$ an odd prime, $\eta \ge 3$, $(\eta, 2q_w) = 1$ and
$\Omega(\eta) \le K$.
\end{lemma}

\begin{proof}
Fix $N$, $L := \log N$ and $y := N - 2$, and put $X_2 := \max(4 \cdot 10^{18}, Y_{\rm low} - 2)$. Then $y \ge X_2$, and $q_w^2 \le Y_{\rm low} - 2$ gives
$3 \le q_w \le \sqrt{X_2}$, so (I6) applies with $d = q_w$ and $x = y$. The classes $a \bmod q_w$ with $(a, q_w) = 1 = (N - a, q_w)$ number at least
$\prod_{3 \le p \le w} (p - 2) = g_w \varphi(q_w)$ and at most $\varphi(q_w)$. Summing (I6) over them, the number of odd primes $p \le y$ in these
classes is at least $g_w \li(y) - 0.64\, \varphi(q_w) \sqrt y \log y - 1$. Each gives $\eta = N - p \ge 3$, odd, with $(\eta, q_w) = 1$.

The bad ones have $n = N - p$ in $E := \{ n \le N : (n, 2q_w) = 1,\ \Omega(n) \ge K + 1 \}$. As in the proof of Lemma~\ref{lem:C3}, with the
primes up to $w$ removed (every such $n$ has $P^-(n) \ge w^+$, so $\Omega(n) \le k_{\max}$), and with this form of Lemma~\ref{lem:Rstar},
\[
 \#E \le N^{1-\delta} + \frac{N}{(1 - \delta) L} \sum_{k = K+1}^{k_{\max}} \Bigl( c_\theta R^{(w)}_{k-1} + \sum_{a=2}^{k} A^{(w)}_a R^{(w)}_{k-a} \Bigr).
\]
Multiply both counts by $L/N$. Since $\li(y) \ge (y - 2)/\log y$ and $\log y \le L$, $L \li(y)/N \ge 1 - 4/N \ge 1 - 4e^{-L_Y}$. The error term
is at most $0.64\, \varphi(q_w) L^2 e^{-L/2}$, which decreases in $L$, and $L/N \le L_Y e^{-L_Y}$; also
$L e^{-\delta L} \le L_Y e^{-\delta L_Y}$. So \eqref{eq:C3GRH} implies that the good primes outnumber the bad ones.
\end{proof}

\begin{lemma}\label{lem:C3GRHnum}
Condition \eqref{eq:C3GRH} holds with $K = 9$ and $\delta = 0.15$ for $(w, Y_{\rm low}, X) = (19, e^{62}, e^{70})$, the left side being
$< 0.147535$ against a right side $> 0.2281295$, and for $(w, Y_{\rm low}, X) = (23, e^{65}, e^{73})$, with $< 0.139061$ against $> 0.2171299$.
\end{lemma}
\begin{proof}
Interval computation, \S\ref{sec:numerics}; here $q_{19}^2 = 4849845^2 < e^{62} - 2$ and $q_{23}^2 = 111546435^2 < e^{65} - 2$.
\end{proof}

\subsection{The sieve range}\label{sec:grhinputs}

We verify (I7) and (I8) using the proof of \cite[Proposition~4.17, (4.37)]{Johnston}, with Lemma~\ref{lem:fixedsieve} in place of
\cite[Theorem~2.1]{Johnston}. Let $u_0=13$, $z=e^{L/M}$, $D_\alpha=N^{1/2-\alpha}$, $H=\sqrt N/L^{b+1}$ and $s=M(1/2-\alpha)$, where $b$
is the exponent written $B$ in \cite[Proposition~4.17]{Johnston}. For each row of the table below, $z\ge694$, $H\ge25$, $1155D_\alpha\le H$
and $2<s\le3$: for the level condition, $\alpha L-(b+1)\log L-\log1155$ already exceeds $0.0744$ and $17.05$, respectively, at the two
left endpoints and increases. Proposition~A.5 of \cite{Johnston} gives the product hypothesis of Lemma~\ref{lem:fixedsieve} with
$\eps=0.00477$ and $\mathcal Q=\{3,5,7,11\}\cap\cP$ ($\cP$ and $g$ as in \S\ref{sec:qrh}), and by Lemma~\ref{lem:shift} the lower
bound in (4.37) holds with $27\eps$ in place of $\eps C_2(\eps)$. With $V(z)\ge U_N M V_*/L$, $|\cA|>N/L$ and $c_{4,G}\le0.081$ from
\cite[Lemmas~4.3, 4.2 and~4.16]{Johnston} respectively, and $e^2h(s)=e^{2-s}$ for $2\le s\le3$, the coefficient of $U_NN/L^2$ in (4.37)
is bounded below by
\[
 M V_*\bigl(f(s)-27\eps e^{2-s}\bigr)-\frac{0.081}{U_{\rm low}L^{b-2}}.
\]
Use $V_*=1-142/L^2$ in the first row and $V_*=(1-1.002M/(z-1))(1-M^2/(2L^2))$ in the second. Both braces are positive, $V_*$ increases
and the subtracted term is nonincreasing, so the following lower bounds hold throughout the indicated half-lines
(\texttt{sieve/code/applications.py} and \texttt{v2/check\_v2\_numbers.py}).
\[
\begin{array}{c|cccc|c}
L\ge & M & \alpha & b & s & \text{coefficient exceeds}\\ \hline
73 & 11 & 0.274 & 2.001 & 2.486 & 5.119\\
200 & 10 & 0.2 & 2 & 3 & 7.637
\end{array}
\]
The first row has the parameters of the proof of \cite[Proposition~4.18]{Johnston} and proves (I7), since $5.119>0.146$. In the second
row $7.637\,U_{\rm low}N/L^2>1$, so $S(\cA,z)\ge2$ and some sifted element $\eta=N-p\ne1$ remains. Every prime factor of $\eta$ is at
least $z$ and $\eta<N=z^{10}$, so $\Omega(\eta)\le9$. This proves (I8).

\begin{lemma}\label{lem:GRHsieve}
Assume GRH. Let $K \ge 1$ be an integer, $73 \le L_1 < L_2$, $0 < \delta < 1$ with $\delta L_1 \ge 2$, $z_1 := e^{L_1/11}$, and let $\eps$ and the
recursive $\mu_j$ of Lemma~\ref{lem:R3} be taken at $z = z_1$ and $M = 11$, with $\eps = S(z_1) + D(\log z_1) + 1/z_1$. Put
$\Phi := \sum_{k=K+1}^{10} [c_\theta \mu_{k-1} + \sum_{a=2}^{k} A_a(z_1) \mu_{k-a}]$. If
\[
 \frac{L_2\, \Phi}{(1 - \delta) \cdot 0.146\, U_{\rm low}} + \frac{L_1^2 e^{-\delta L_1} + 5 L_2^2 e^{-L_1}}{0.146\, U_{\rm low}} < 1,
\]
then every even $N$ with $L_1 \le \log N \le L_2$ is $p + \eta$ with $\eta \ge 2$, $P^-(\eta) \ge N^{1/11}$ and $\Omega(\eta) \le K$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:S4} applies without Lemma~\ref{lem:P}, with (I7) in place of (I4$'$) and $M = 11$: $z = N^{1/11} \ge z_1$, a
$z$-rough $n < z^{11}$ has $\Omega(n) \le 10$, the bad elements number at most $N^{1-\delta}$ plus the count of Lemma~\ref{lem:R3}, which is
bounded by its value at $z_1$ because $S(z)$, $D(\log z)$, $1/z$, $1/(z - 1)$ and $A_a(z)$ decrease in $z$, and one sifted element may be $1$.
The term $5 L_2^2 e^{-L_1}$ is more than this needs.
\end{proof}

\begin{lemma}\label{lem:GRHsievenum}
With $K = 9$, the condition of Lemma~\ref{lem:GRHsieve} holds on each of the $238$ intervals of \S\ref{sec:numerics}, which cover
$73 \le \log N \le 7.7 \cdot 10^6$; the largest left side is $< 0.000265$.
\end{lemma}
\begin{proof}
Interval computation, \S\ref{sec:numerics}. Here $z_1 \ge e^{73/11} > 761$, and $S(z_1)$ is bounded by enclosed prime sums below $10372$ and
by $D(\log x)$ above, using that $\sum_{p \le x} 1/p - \log\log x - B$ decreases between consecutive primes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:GRH}]
For $N \le 4 \cdot 10^{18}$ use (I1). For $4 \cdot 10^{18} \le N \le e^{62}$ use Lemma~\ref{lem:C3} with $\delta = 1/5$ and $K = 9$
(Lemma~\ref{lem:C3num}); this step is unconditional. For $e^{62} \le N \le e^{73}$ use Lemma~\ref{lem:C3GRH} with Lemma~\ref{lem:C3GRHnum}: the
pieces $[e^{62}, e^{70}]$ and $[e^{65}, e^{73}]$ overlap. For $73 \le \log N \le 7.7 \cdot 10^6$ use Lemma~\ref{lem:GRHsieve} with
Lemma~\ref{lem:GRHsievenum}. For $\log N > 7.7 \cdot 10^6$ use (I8), which holds from $\log N = 200$.
In every range $\eta \ge 2$ and $\Omega(\eta) \le 9$.
\end{proof}

\begin{corollary*}
If the proof of the generalised Riemann hypothesis for Dirichlet $L$-functions announced by L.~Alp\"oge and formalised in Lean
\cite{Alpoge} stands, then, without the standing assumption of this section, the bound $9$ of Theorem~\ref{cor:GRH} holds: every even $N \ge 4$ is $p + \eta$ with
$p$ prime, $\eta \ge 2$ and $\Omega(\eta) \le 9$.
\end{corollary*}

\begin{remark}
The value $8$ is not established by these steps. With $K = 8$, $w = 29$, $Y_{\rm low} = e^{65}$, $X = e^{73}$ and $\delta = 0.15$, the left side of
\eqref{eq:C3GRH} is $> 0.363$ and the right side is $< 0.189$, and the left side of \eqref{eq:C3} at $X = e^{73}$, $K = 8$ and
$\delta = 1/5$ is about $1.004$. These are failures of sufficient conditions at these parameters, not proofs that $8$ cannot be reached. The sieve range alone passes $K = 8$ when Lemma~\ref{lem:P} is added
for $z_1 \ge 8 \cdot 10^9$. Larger $w$ lowers the bad count but costs $\varphi(q_w)$ in the error term, which is why the middle range is cut into
pieces with growing $w$.
\end{remark}
\section{Computations}\label{sec:numerics}
{\sloppy

Apart from the discrete convolutions bounding the integrals $J_m$, described below, every numerical step was carried out in outward-rounded
interval arithmetic (mpmath \texttt{iv}) or ball arithmetic (Arb, via python-flint), with decimal inputs treated as exact rationals and
Euler's constant and Mertens' constant enclosed. The independent audit (separately written Arb scripts in the supplement's \texttt{audit/}
directory) and the other independent checks for the version~1 certificates are identified below.
The supplement is the \texttt{anc/} directory of the paper's record, and each script below is named by its path in it.
For the version~1 certificates, \texttt{run\_all.sh.txt} runs the programs, \texttt{compare.py} compares the outputs with the stored records,
and \texttt{SHA256SUMS.txt} and \texttt{REPRODUCTION.md} record the hashes and the run.

Version~2 adds three directories to the supplement, and \texttt{REPRODUCTION\_v2.md} lists their files and how to rerun them.
\texttt{erratum/} computes the piece of Lemma~\ref{lem:S4} up to $\log N = e^{32.72}$, the added interval of Theorem~\ref{thm:B}
and, in \texttt{erratum/src/corollary4.py}, the final inequality behind (I5);
its \texttt{replay.sh.txt} regenerates the revised certificates from copies of the files above. \texttt{sieve/code/applications.py} and
\texttt{v2/check\_v2\_numbers.py} are separately written Arb computations of the constants in Lemma~\ref{lem:shift} and of the table in
\S\ref{sec:grhinputs}; the second also checks the numbers in Remark~\ref{rem:inner} and, on every interval of Theorem~\ref{thm:B},
that $f(s_1/(1 + \eps_J)) > f(s_1) - \Delta e^{2 - s_1}$. Of the computations added in version~2, those for
Lemma~\ref{lem:S4} and Theorem~\ref{thm:B} also have two separately written implementations; the evaluation behind (I5) has one.
The certificates of (I4$'$) in Appendix~\ref{app:js} are those of version~1, unchanged.

\subsection*{The middle range}
For Lemmas~\ref{lem:C3num}, \ref{lem:C4num} and~\ref{lem:C3GRHnum}, the coefficients $R^*_j$ and $R^{(w)}_j$ are computed from the recurrence
in the remark after Lemma~\ref{lem:Rstar}, all of whose terms are nonnegative. The prime sums $P_{13}(k)$, $P_w(k)$, $A_a$ and $A^{(w)}_a$
are summed exactly over the primes up to $10^5$ (or $1000$--$2000$ for large $k$), and every truncation is carried as an enclosure: the tails
$\sum_{n > P} n^{-k} \le P^{1-k}/(k-1)$, the integral tails of $A_a$ for $a \le 80$, a geometric bound for $a > 80$, and an enclosure of
Mertens' constant. So for \texttt{author/cert\_C3s.py} and \texttt{third/t2\_check/c3\_grh.py} the computed interval encloses the left side
itself; its upper end proves a condition and its lower end disproves it at the stated parameters. \texttt{second/cert\_C3.py} and
\texttt{second/cert\_C4.py} compute upper bounds.
\begin{itemize}
\item Lemma~\ref{lem:C3num}: at $(e^{1800}, 18)$, the enclosure is $[0.209698, 0.209801]$ in mpmath \texttt{iv} (\texttt{author/cert\_C3s.py})
 and the Arb upper bound is $0.2098006747\ldots$ (\texttt{second/cert\_C3.py}); the independent audit's bound (\texttt{audit/t2v6/audit\_c4.py}) is
 $< 0.2097564$. At $(e^{1800}, 17)$ the enclosure is $[0.564615, 0.564888]$. At $(e^{350}, 14)$ the Arb upper bound is
 $0.1497600658\ldots$, and \texttt{author/cert\_C3s\_v7.py}, which evaluates \texttt{author/cert\_C3s.py}, gives the enclosure
 $[0.149686, 0.149761]$. At $(e^{62}, 9)$ the mpmath enclosure is $[0.241321, 0.241386]$ (the case $w = 11$ of
 \texttt{third/t2\_check/c3\_grh.py}, which is Lemma~\ref{lem:C3}), and the independent audit's Arb bound
 (\texttt{audit/t2v6/audit\_grh9.py}) is $< 0.2413750$.
\item Lemma~\ref{lem:C4num}: the Arb upper bound is $0.4068036291\ldots$ (\texttt{second/cert\_C4.py}), of which the term with $(1 + \eps_Y)$
 contributes at most $0.360897\ldots$ and the rest at most $0.045906\ldots$; the independent audit's bound
 (\texttt{audit/t2v6/audit\_c4.py}) is $< 0.4067970$. The right side is enclosed as $0.98665909713\ldots$.
\item Lemma~\ref{lem:C3GRHnum}: \texttt{third/t2\_check/c3\_grh.py} (mpmath \texttt{iv}) gives $< 0.147535$ and $< 0.139061$ against right
 sides enclosed above $0.2281295$ and $0.2171299$; the independent audit's Arb bounds (\texttt{audit/t2v6/audit\_grh9.py}) are
 $< 0.1475264$ and $< 0.1390529$.
\end{itemize}

\subsection*{The integrals $J_m$}
For Lemmas~\ref{lem:S4num}, \ref{lem:GRHsievenum} and the grids of Theorem~\ref{thm:B}, $J_m(w)$ is bounded above by cell sums: the region
$\{u_i \ge 1, \sum u_i \le w\}$ is covered by the cubes $\prod [1 + n_i/H_c, 1 + (n_i+1)/H_c)$ whose lower corners lie in the region, and
each cube carries the weight $\prod 1/(H_c + n_i)$ or $\prod \log(1 + 1/(H_c + n_i))$, which bounds $\int du/u$ over the cell. So
$J_m(w) \le \sum_{n \le (w - m)H_c} D_m(n)$, where $D_m$ is the $m$-fold discrete convolution of the cell weights. The convolutions are
direct (not by FFT), in binary64 with all terms nonnegative; every weight is multiplied by $1 + 10^{-15}$ (the logarithmic weights by
$1 + 10^{-14}$) and every convolution and extracted sum by $1 + 10^{-10}$, which exceeds the accumulated rounding error
($< 3.38 \cdot 10^{-12}$ relative for the lengths used). The assembly of Lemma~\ref{lem:R3} and of the conditions is in interval or ball
arithmetic. In every application of Lemma~\ref{lem:Fp} the certificates bound $N_j(w)$ by $\sum_{i=0}^{j}\binom{j}{i}\eps^i J_{j-i}(w)$, with
$\eps$ exactly as stated there. This is at least the closed form of Lemma~\ref{lem:Fp}, because $J_{j-i}(w-i) \le J_{j-i}(w)$, and the same
holds for the cell sums. So the values quoted below are upper bounds for the left sides as printed. The independent audit checked the cell bounds,
every inflated weight and every extracted sum used against Arb enclosures (\texttt{audit/t2v6/check\_float\_cells.py}), and recomputed the
convolutions wholly in 256-bit Arb for Lemma~\ref{lem:S4num} (both cell choices), Lemma~\ref{lem:GRHsievenum} and the $950$ version~1 intervals of
Theorem~\ref{thm:B}; every condition holds there as well.

\subsection*{The Johnston--Starichkova range}
Lemma~\ref{lem:S4num}: at $H_c = 400$ and $\delta = 0.01$, the certificates also use the common remainder
$(L_0^2 e^{-\delta L_0} + 5 L_3^2 e^{-L_0})/(c\,U_{\rm low})$ on both pieces. It dominates the remainder in \eqref{eq:S4}, since
$t^2 e^{-\delta t}$ decreases for $t \ge 2/\delta$. In addition, \texttt{third/t2\_check/cert\_S3P\_K18.py} replaces $0.6601618158$ in
$U_{\rm low}$ by the smaller certified lower bound $0.66016175369\ldots$ of the twin-prime constant
(\texttt{third/js\_cert/tp\_bound.py}). Each of these changes can only increase the left side. With them,
\texttt{third/t2\_check/cert\_S3P\_K18.py} (logarithmic cells; the certificate of record) gives $1.339973\ldots \cdot 10^{-6}$ and
$0.448050660\ldots$ on the two pieces, and \texttt{second/cert\_S4.py} (rational cells, $U_{\rm low}$ as defined) gives
$1.339973\ldots \cdot 10^{-6}$ and $0.4540790\ldots$. The independent audit's bounds (\texttt{audit/t2v6/audit\_s4.py}), made in the same
way with the twin-prime bound $0.6601617536$, are $< 0.448050660231$ and $< 0.454079084257$. The coefficients $9.8036$ and $26.218$ are read
from the certificate of (I4$'$), Appendix~\ref{app:js}, which has two interval implementations: one in mpmath \texttt{iv}
(\texttt{third/js\_cert/js\_cert.py}, with its twin-prime constant \texttt{third/js\_cert/tp\_bound.py}) and one in
256-bit Arb (\texttt{audit/audit\_js.py}). For the piece
$(3000, e^{32.72}, 26.218)$ in the proof of Theorem~\ref{thm:A}, copies of the three certificates of Lemma~\ref{lem:S4num} above with
$32.7$ replaced by $32.72$ (made by \texttt{erratum/src/prepare\_a.py}) give $0.4571018746\ldots$ with logarithmic cells (the certificate of record) and $0.4632520373\ldots$ with rational
cells, and the independent audit gives $< 0.4571018739$ and $< 0.4632520802$ (\texttt{erratum/expected/A\_S4\_*.txt}).

\subsection*{The interval grids for Theorem~\ref{thm:B}}
The range $350 \le \log N \le 51046$ is covered by $501$ intervals and $51046 \le \log N \le 159011874857757$ by $449$ intervals, generated
with successive endpoint ratios $1.01$ and $1.05$, the last interval of each grid shortened to reach its endpoint. On each interval the
parameters $(M, \lambda)$ are chosen by a floating-point search, and then every hypothesis of Lemma~\ref{lem:T} (integrality, $L_1 \ge 300$,
$\lambda \le 100$, $H \ge 25$, $z_1 \ge 10372$ as an interval comparison, $s_1 > 2$ and $s_1, s_2 \le 4$ ($s_1 \le s_2$ because $s$
increases with $L$), positivity of $F(s_1)$ and of the $V$ factors, and $z_1 \ge 8 \cdot 10^9$ on the second grid) and the final inequality
are checked in interval or ball arithmetic, with $\delta = 0.05$ and rational cells with $H_c = 200$; the selected $(M, \lambda)$ of every
interval are in the supplement's parameter files. The certificates are \texttt{second/cert\_qrhB3.py} and \texttt{second/cert\_qrhB3p.py}.
Both call the author's \texttt{margin\_iv} from \texttt{author/cert\_qrh\_range.py} with its own $K$ set to $M - 1$, so that it returns
$\mathrm{main} - \mathrm{rem} - e^{-L_1}$; \texttt{margin\_iv} applies the gates on $M$, $L_1$, $\lambda$, $H$, $s_1$, $s_2$, $F(s_1)$ and
the $V$ factors, but of the gates on $z_1$ it checks only $z_1 \ge 694$ and $z_1^{M-1} \ge 10372$. The gate $z_1 \ge 10372$ is applied by
the two scripts themselves, which search only over $\log z_1 \ge \log 10372 + 0.01$ and assert $z_1 > 10372$ in ball arithmetic on every
interval, and the gate $z_1 \ge 8 \cdot 10^9$ by \texttt{second/cert\_qrhB3p.py}, also in ball arithmetic. Over the two grids, $z_1 > 10493$
(with $M \le 48$) and $\log z_1 \ge 1595.1875$ (with $M \le 32$). No interval fails; the least relative margins
$(\mathrm{main} - \mathrm{rem} - e^{-L_1} - \mathrm{bad})/\mathrm{main}$ (with $\mathrm{bad}_P$ on the second grid) are $0.9030\ldots$ and
$0.4237\ldots$, and the independent audit's Arb calculation of the second (\texttt{audit/t2v6/audit\_v6.py}, all 950 intervals) is
$> 0.42371750647$. The constant $c_E$ (\texttt{cE\_i} in \texttt{author/cert\_qrh\_range.py}) is the term-by-term majorant of
Proposition~\ref{prop:psi} on the rectangle $t \in [e^{L_1/2}, e^{L_2}]$, $q \le H(L_2)$: the terms decreasing in $L$ are evaluated at $L_1$
and the increasing ones (the $Z_1$ term, with $T' \le 1 + e^{L_2/8}$ and $q = H(L_2)$) at $L_2$.
The added interval $[159011874857757, 162224127810051]$ in the proof of Theorem~\ref{thm:B} was certified in the same way, with
$\Delta = 0.73458$, by a copy of \texttt{second/cert\_qrhB3p.py}, which selected $(M, \lambda) = (20, 1/10)$, and by a copy of
\texttt{audit/t2v6/audit\_v6.py}, which encloses both $\lambda = 1/10$ and its binary64 value (both copies are made by
\texttt{erratum/src/prepare\_b.py}); the relative margin exceeds $0.42791084$ in both, and the parameters are recorded in
\texttt{erratum/expected/B\_budget/cert\_qrhB3p\_K14\_159011874857757\_162224127810051.json}.

\subsection*{The sieve range under GRH}
Lemma~\ref{lem:GRHsievenum}: \texttt{third/t2\_check/cert\_grh\_sieve.py} covers $[73, 7.7 \cdot 10^6]$ by $238$ intervals with endpoint ratio
$1.05$, takes $H_c = 400$, chooses $\delta$ among $0.30$, $0.25$, $0.20$, $0.15$, $0.10$, $0.05$ and $0.01$ with $\delta L_1 \ge 2$ on each interval, and
bounds $S(z_1)$ for $z_1 < 10372$ by the values at primes of $\sum_{p \le x} 1/p - \log\log x - B$, which decreases between consecutive
primes, together with $D(\log x)$ above $10372$. The largest left side is $0.0002645896\ldots$, on the last interval. The independent
audit's Arb grid (\texttt{audit/t2v6/audit\_grh9.py}; exact rational endpoints, $H_c = 400$) gives every row below $0.000265$.

\subsection*{What limits the method}
For Theorem~\ref{thm:A} the binding steps at $K = 17$ are Lemma~\ref{lem:C3} at $e^{1800}$, Lemma~\ref{lem:C4} (upper bound about $1.07$)
and the second piece of Lemma~\ref{lem:S4} (about $14.3$). For Theorem~\ref{thm:B}, $K = 13$ would need the sieve range to start lower than
$e^{350}$, which needs Lemma~\ref{lem:T} with $z_1 < 10372$ (possible through the general form of Lemma~\ref{lem:Fp}, with
$\eps = S(z_1) + D(\log z_1) + 1/z_1$) and Lemma~\ref{lem:Q} below $L = 300$, and the top range, where $13$ is not established on $103$ of
$449$ intervals at the parameters found by the search. Under GRH the binding step for $K = 8$ is the middle range at $e^{73}$.\par}
\appendix
\section{Proof of Proposition~\ref{prop:psi}}\label{app:psi}

Throughout, $\chi$ is primitive modulo $q > 1$, $t \ge 16$ and $3 \le h \le t$.
We use the Brun--Titchmarsh inequality of Yamada \cite[Theorem 2]{Yamada}, which sharpens Montgomery--Vaughan \cite{MV}: for $x > 0$
and $y > 1$, $\pi(x + y) - \pi(x) < 2y/(\log y + 0.8601)$. We apply it only with the integer length $H = \lceil h \rceil$:
$\pi(t + h) - \pi(t) \le \pi(t + H) - \pi(t) < 2H/(\log H + 0.8601) \le 2(h + 1)/(\log h + 0.8601) \le 2h/\log h$, the last step
because $\log h \le 0.8601 h$. We also use the zero count of \cite[Corollary 1.2]{BMOR21}: for $\chi$ of conductor $q > 1$ and $T \ge 5/7$,
the number $N(T, \chi)$ of zeros $\rho = \beta + i\gamma$ with $0 < \beta < 1$ and $|\gamma| \le T$ satisfies
$|N(T, \chi) - \frac{T}{\pi}\log\frac{qT}{2\pi e}| \le 0.298 \log(qT) + 4.358$. Put $a = 0.298$, $b = 4.358$,
$N^+(u) := \frac{u}{\pi}\log\frac{qu}{2\pi e} + a\log(qu) + b$.

\emph{The weight.} Let $r_t(u) = 1$ on $[0, t]$, $(t + h - u)/h$ on $[t, t + h]$, $0$ for $u \ge t + h$, let $r_1$ be the same with
$(t, h) = (1, 1)$, and $w = r_t - r_1$. Then $w$ is continuous, supported on $[1, t + h]$, and since $\Lambda(1) = 0$ and $r_1(n) = 0$ for
$n \ge 2$, $\psi_w := \sum_n \Lambda(n)\chi(n) w(n) = \sum_n \Lambda(n)\chi(n) r_t(n)$. Hence $|\psi(t, \chi) - \psi_w| \le \sum_{t < n < t+h}
\Lambda(n)$. By Brun--Titchmarsh the primes contribute at most $\log(t + h) \cdot 2h/\log h$; for $k \ge 2$ there are at most
$(t + h)^{1/k} - t^{1/k} + 1 \le h/(k\sqrt t) + 1$ prime powers $p^k$ in $(t, t + h]$, each weighted $\log p \le \log(t + h)/k$, so they
contribute at most $\log(t + h)(0.65 h/\sqrt t + \log\log_2(t + h) + 1)$.

\emph{The transform.} $W(s) := \int_0^\infty w(u) u^{s-1}\,du = W_t(s) - W_1(s)$ with
$W_t(s) = \frac{(t+h)^{s+1} - t^{s+1}}{h s (s+1)} = \frac{1}{hs}\int_t^{t+h} u^s\,du$ and $W_1(s) = \frac{2^{s+1} - 1}{s(s+1)}$. Both have a
simple pole at $s = 0$ with residue $1$, so $W$ is entire, $W(s) = O(|s|^{-2})$ in vertical strips, and $|W(s)| \le 2/|s|^2$ on
$\operatorname{Re} s = -U$ for every half-odd $U \ge 7/2$.

\emph{The explicit formula.} By Mellin inversion (absolutely convergent on $\operatorname{Re} s = 2$),
\[
 \psi_w = \frac{1}{2\pi i}\int_{(2)} \Bigl(-\frac{L'}{L}(s, \chi)\Bigr) W(s)\,ds .
\]
Shift the contour to $\operatorname{Re} s = -U$ along
horizontal segments at heights $\pm T_k \to \infty$ chosen with $\bigl||\gamma| - T_k\bigr| \gg 1/\log(qT_k)$ for all zeros; there
$|L'/L(s, \chi)| \ll \log^2(qT_k)$ for $-1 \le \sigma \le 2$ and $\ll \log(q|s|)$ for $\sigma \le -1$, while on $\operatorname{Re} s = -U$,
$|L'/L| \ll \log(q(U + |\tau|))$ \cite[Chapters 17 and 19]{Davenport}. Only the existence of such heights and these growth rates are used, so
no constant is lost. As $\chi$ is nonprincipal there is no pole at $s = 1$, and $\psi_w = -\sum_\rho W(\rho)$ over all zeros of $L(s, \chi)$,
trivial and nontrivial, with multiplicity, the sum converging absolutely.

\emph{Nontrivial zeros.} By the hypothesis and the functional equation, $1/8 \le \beta \le 7/8$, so $|\rho| \ge 1/8$ and $|\rho + 1| \ge |\rho|$.
From the two forms of $W_t$, $|W_t(\rho)| \le (t+h)^{\beta}\min\bigl(1/|\rho|,\ 2T'/(|\rho||\rho+1|)\bigr)$, so
$\sum_\rho |W_t(\rho)| \le (t + h)^{7/8} Z_1(q, T')$ with $Z_1(q, T') := \sum_\rho \min(1/|\rho|, 2T'/(|\rho||\rho+1|))$. Also
$|W_1(\rho)| \le (2^{\beta+1} + 1)/(|\rho||\rho+1|) \le 4.67/(|\rho||\rho+1|)$, and we put $Z_2(q) := \sum_\rho 1/(|\rho||\rho+1|)$.
Split the zeros with $|\gamma| \le T'$ into $|\gamma| \le 1$ (each term $\le 8$, at most $N(1) \le N^+(1)$ of them) and $1 < |\gamma| \le T'$
(each term $\le 1/|\gamma|$); for $|\gamma| > T'$ use $2T'/\gamma^2$. Stieltjes integration by parts against $N(u) \le N^+(u)$ ($u \ge 5/7$),
dropping a nonpositive boundary term, gives
\[
 Z_1(q, T') \le 7N^+(1) + \int_1^{T'} \frac{N^+(u)}{u^2}\,du + 4T'\int_{T'}^\infty \frac{N^+(u)}{u^3}\,du,
\]
and evaluating the integrals gives the bound for $Z_1$ in Proposition~\ref{prop:psi}. Similarly
$Z_2(q) \le \frac{64}{9}N(1) + \sum_{|\gamma| > 1}\gamma^{-2} \le (\frac{64}{9} - 1)N^+(1) + 2\int_1^\infty N^+(u)u^{-3}\,du$, which gives the
bound for $Z_2$ (as $55/9 < 6.12$).

\emph{Trivial zeros.} They are at $0, -2, -4, \dots$ for even $\chi$ and at $-1, -3, \dots$ for odd $\chi$. One has
$|W(0)| \le \log(t + h) + 1$, $|W(-1)| \le 1/t + \log 2 \le 1$, and $|W(-k)| \le t^{-k}/k + 1/(k(k-1))$ for $k \ge 2$, summing to at most
$1.01$; in all, at most $\log(t + h) + 3.1$.

Collecting the terms gives $|\psi(t, \chi)| \le E(t, h, q)$; the term $h/2 + 3/2$ in $E$ (which comes from the principal character in the
general statement) is not needed here and is kept only as a harmless upper bound. \qed
\section{The coefficient in (I4$'$)}\label{app:js}

We use the parameters of (I4): $(Y_0,\alpha_1,\alpha_2,C)=(7.9,7,2,3.98)$,
$u_0=400$, $\delta=1.3$, $\alpha=1/4$, and $M=40$.
We use $\eps=0.0005543$ and $\xi\le801$ from \cite[proof of Theorem~1.3]{JS}.
For each even $N\ge X_2'$, apply \cite[Theorem 4.2]{JS} separately with $X_2=N$, with Lemma~\ref{lem:fixedsieve} in place of
\cite[Theorem~6]{BJS}. Each sequence sifted in that proof has a single density on the primes not removed, and the above $\eps$ gives the
product hypothesis. Since $27\eps<113\eps$, Lemma~\ref{lem:shift} gives the inequalities of \cite[Theorem~6]{BJS} with the values
$C_1(\eps)=113$ and $C_2(\eps)=114$ used in \cite[proof of Theorem~1.3]{JS}, and with $C_1(\eps)=C_2(\eps)=114$; these constants are
thus justified by Appendix~\ref{app:sieve} rather than by \cite[Table~1]{BJS}.
Write
\begin{gather*}
 L=\log N\ge L_0:=2736.86,\quad w=L-5\log L,\\
 j(w)=\frac{1.3841\cdot7\log w}{\log(7\log w)},\quad
 s_J(L)=40\left(\frac14-\frac{14\log L}{L}\right).
\end{gather*}
For the $\ell+1$ remainder sums indexed by $0\le j\le\ell$ in \cite[(146)]{BJS}, imported in \cite[Theorem 4.2(b)]{JS},
we use $\ell+1\le \kappa(t):=1.3841t/\log t$ whenever $k_1\le e^t$ is odd and squarefree,
$\ell=\omega(k_1)$ and $t\ge55$. Indeed, let $t_m$ be the logarithm of the product
of the first $m$ odd primes and let $p_m$ be the last of these primes.
We have $t_{18}=\log(3\cdot5\cdots67)>56.63$, $\kappa(55)>18$ and $\kappa(t_{18})>19$.
Below $t_{18}$ there are at most $17$ prime factors. Beyond it, $\kappa'$ decreases and
$t_m< c_\theta p_m$ by (I3), so
\[
 \kappa(t_m)-\kappa(t_{m-1})\ge \kappa'(t_m)\log p_m
 \ge 1.3841(1-1/\log t_m)(1-\log c_\theta/\log t_m)>1
 \qquad(m\ge19).
\]
Induction and monotonicity of $\kappa$ give the claim. Here $t=7\log w>55$ and $\kappa(t)=j(w)$.
Set $\mathfrak S_2=\prod_{p>2}(1-(p-1)^{-2})$ and $T=2e^{-\gamma}\mathfrak S_2$.

\emph{Correction to the definition of $a$.}
In \cite[\S2.1, p.~5]{JS} (arXiv v3), the denominator $\log^{1+\delta}n$
in $a(X_2)$ should read $\log^\delta n$, as in the definition (138) of \cite{BJS}. We use
\[
 a(X_2)=a_1(X_2)\max_{n\ge X_2}\left[
 \frac{\log\log\log n}{\log^\delta n}\mathfrak S_2^{-1}
 \left(e^\gamma\log\log(\log^{\alpha_1}x_1(n))
 +\frac{2.5}{\log\log(\log^{\alpha_1}x_1(n))}\right)\right].
\]
This is supported by the proof of \cite[Theorem 44(b)]{BJS} imported in
\cite[Theorem 4.2(b)]{JS}: the error bound
$a_1NV^{(\ell)}\log\log\log N/\log^{1+\delta}N$ becomes
$a_1|A|V^{(\ell)}\log\log\log N/\log^\delta N$ using $|A|>N/\log N$.
The theorem expresses the error relative to $|A|V(z)$.
Neither $a_1$ nor the outside factor changes. The authors' Mathematica notebook for the unconditional case
(\url{https://github.com/DJmath1729/prime_and_almost_prime}, commit \texttt{b2330c99d8}, definition of $a$) also uses $\delta$.

\emph{Hypotheses.}
The condition $\log\log x_1(X_2)\ge7.9$ reads $w\ge e^{7.9}$.
At $L=L_0$, $w-e^{7.9}>0.00483894$, and the other conditions have margins
\begin{gather*}
 \frac w2-7\log w-7\log L>1237.94,\quad
 7\log L-\log10^9>34.67,\quad 1-801/L^2>0.999893,\\
 \frac1{74}-\eps>0.012959,\quad
 \frac L4-7\log w-2.5\log L-400(1+9\cdot10^{-7}/\log400)>209.12,\\
 0.2L-14\log L>436.56,\qquad w^{1.3}>28853.95>3022.
\end{gather*}
These margins persist: $w$ increases, $\log L/L$ decreases, and the support
and level expressions have positive derivatives.
Also $N\ge4\cdot10^{18}$, $z_0=N^{1/40}>10^{12}$, and $w^{1.3}>15015$,
so $\eps_1(N,\delta)\le1/11$. Finally $s_J(L)\ge8.3805685>7$, giving
$f(s_J(L)),f(10)\ge1-\rho$ and $\overline m\le\rho$, where $\rho=0.000105$.
Here $f$ increases and $F$ decreases to $1$ (see \cite[\S2]{JS}), so these follow from $1-f(6)\le1.05\cdot10^{-4}$ and
$F(7)-1\le5\cdot10^{-6}$; ball arithmetic on the closed forms quoted there gives $1-f(6)=1.0493998\ldots\cdot10^{-4}$ and
$F(7)-1=4.9945225\ldots\cdot10^{-6}$ (\texttt{author/fF\_enclose.py}).
We use $h(s_J(L))<0.000082075421$; the bound $h\le10^{-5}$ printed in
the proof of \cite[Theorem 1.3]{JS} is too small
($h(s_J(L))>8.4\cdot10^{-5}$ at their $X_2$).

\emph{Suprema and decreasing majorants.}
In the supremum defining $p_2$, $Q(x_1(N))$ and $\nu(x_1(N))$ are fixed
while $t=\log y\ge w$ varies. The $C$ contribution is constant, and
$t^2e^{-\nu t}$ decreases since $\nu w>11.92>2$.
The remaining terms decrease, so the supremum is attained at $y=x_1(N)$.
The arXiv v3 definition of $p_2$ in \cite[\S2.1]{JS} contains a stray line
``$+18.78(\log y)^{2.515}\exp(-0.8274\sqrt{\log y})+c_1p_3(y)$'' with $p_3$ undefined.
It is not in the authors' notebook, and we omit it; its first term is below $2\cdot10^{-9}$ here.
For $c_1$, the exponent $E_P(t)=t/(2\cdot2.0452\cdot7\log t)$ satisfies
$dE_P/d\log t>10.41497>2$; its denominator improves and its other terms decrease.

Put $r(L)=\log\log L$ and $q(L)=\log(7\log w)$, and define
\begin{align*}
 M_3(L)&=\left(\frac{1.5}{L}+\frac{L+7\log L}{L-7\log L}\right)
 \left(\frac Lw\right)^{1.3}
 \left[e^\gamma\left(1+\frac{\log1.3}{r(L)}\right)
 +\frac{2.5}{\log(1.3\log w)r(L)}\right]
 +\frac{1.3841L^{3.3}e^{-L}}{\log L\,r(L)},\\
 \Gamma(L)&=\frac{1.3841\cdot7\log L}{L^{0.7}r(L)q(L)},\\
 A_*(L)&=\frac{r(L)}{\mathfrak S_2L^{1.3}}
 \left[e^\gamma(\log7+r(L))+\frac{2.5}{q(L)}\right].
\end{align*}
Then $c_3(N)\le M_3(L)$, $a_1(N)\le c_2(N)\Gamma(L)+M_3(L)$, and
$a(N)\le[c_2(N)\Gamma(L)+M_3(L)]A_*(L)$.
All three majorants decrease for $L\ge L_0$.
For $M_3$, use the decrease of $\log L/L$ and the displayed positive factors.
For $\Gamma$, use the decrease of $\log L/L^{0.7}$ and the increasing denominators.
For the first term of $A_*$, the numerator's logarithmic derivative is
\[
 \frac1{\log L}\left(\frac1{r(L)}+\frac1{\log7+r(L)}\right)<1.3;
\]
for its second term, $r(L)/L^{1.3}$ decreases and $q(L)$ increases.
The terms of $c_2$ decrease as well. In particular $a(N)<0.00379644$ for $L\ge L_0$.

\emph{Finite interval computation.}
Let $E_i(L)=\eps C_i(\eps)e^2h(s_J(L))$ and set
\[
 \mathfrak B(L)=1-\rho-\rho/11-(1+1/11)E_2(L)
 -(3/11+a(N))(\rho+E_1(L))-a(N)-1602/L^2.
\]
The factor $40(1+\xi/L^2)$ in case (b) cancels its reciprocal in the final
remainder term. Once $\mathfrak B(L)>0$, dropping the excess positive factor gives
\[
 C_b(L)=40\mathfrak B(L)-\frac{c_4^*(N)j(w)}{LT}.
\]
We enclose this expression on $[L_0,3000]$, retaining the denominator $L$.
For each interval, evaluate $M_3,\Gamma,A_*$ at its left endpoint and enclose
$c_2(N)$ on the whole interval.

The certificate \texttt{audit/audit\_js.py}, with output \texttt{expected/audit/audit\_js.json}, uses
256-bit Arb arithmetic and exact rational endpoints. It verifies a cover by
twelve adjacent intervals with no gaps. With $C_1=C_2=114$ and the certified
bound $\mathfrak S_2>0.6601617536$, the minimum lower enclosures are
$>38.41700825$ in case (a) and $>9.80367826$ in case (b).
The brace is positive on every interval. The output retains every interval
and its bounds; the first is
$[136843/50,280267621/102400]=[2736.86,2736.988486328125]$.
The certificate also checks $C_1=113$, as given in \cite{JS}.
An mpmath interval implementation, \texttt{third/js\_cert/js\_cert.py}, confirms
the conservative conclusions $C_a>38.417$ and $C_b>9.8036$.

\emph{Infinite tail.}
For $L\ge3000$, replace $w/L$ by 1 in the positive remainder terms and freeze
$1/\beta$ at its upper bound at $L=3000$.
Including $j$, the delicate exponential terms have adverse logarithmic
derivatives at most $1+2/\log w_0<1.254$.
The exponent derivatives satisfy
\[
 \frac{dE_P}{d\log w}>10.41497,\qquad
 \frac{dE_S}{d\log w}>1.45786,\qquad
 E_S(w)=\frac{100w^{0.35}}{1.3^2\log^2w},
\]
and both increase. Thus these terms decrease. The $C$ term and remaining
power and exponential terms decrease even after multiplication by $j$.
The partial-summation multiplier decreases. For the deletion term times $j/L$,
an upper logarithmic derivative is $-1/2+0.5/L+1/(w\log w)<0$.
Also $M_3,\Gamma,A_*$ decrease, while $s_J(L)$ increases and $h(s_J(L))$ decreases.
Evaluation at 3000 gives coefficients $>39.28$ in case (a) and $>26.218$ in case (b): both implementations give more than
$26.2182$ in case (b), and \texttt{audit/audit\_js.py}, with $C_1=C_2=114$, encloses it above $26.21829064$.

The coefficients therefore exceed $38.417$ and $9.8036$ on $[L_0,3000]$, and $39.28$ and $26.218$ for $L\ge3000$.
Their positivity and $|A|>N/L$ give
$S(\cA,N^{1/40})>9.8036\,U_NN/L^2$ for every even $N$ with $L_0\le\log N\le3000$, and
$S(\cA,N^{1/40})>26.218\,U_NN/L^2$ for every even $N$ with $\log N\ge3000$, proving (I4$'$).
\section{A linear sieve bound with the product hypothesis at \texorpdfstring{$z$}{z} only}\label{app:sieve}

The proof of \cite[Lemma~11]{BJS}, and of \cite[Proposition~2.6]{Johnston}, applies the induction hypothesis to $(D/p,p)$ for primes
$p<z$, and in the case $n$ odd, $1\le s<3$, it also uses the endpoint $D^{1/3}$. It therefore uses
$\prod_{u\le q<v}(1-g(q))^{-1}\le K\log v/\log u$ for upper endpoints $v<z$. The hypothesis of \cite[Theorem~6]{BJS} and
\cite[Theorem~2.1]{Johnston} states this bound for $v=z$ only, and in our applications it can fail for smaller $v$
(Remark~\ref{rem:inner}). A public repository \cite{Visio} states independently that the induction in \cite{BJS} uses the product
hypothesis at upper endpoints below~$z$. We use instead the following bound, whose proof needs the product hypothesis only at $z$. It assumes a single
density $g$, as in each of our applications.

\begin{lemma}\label{lem:fixedsieve}
Let $\cA=(a(n))_{n\ge1}$ with $a(n)\ge0$ and $|\cA|=\sum_na(n)<\infty$. Let $\cP$ be a set of primes, $\mathcal Q\subseteq\cP$ a finite
set, $Q$ the product of the elements of $\mathcal Q$, $P(z)=\prod_{p\in\cP,\,p<z}p$ and $S(\cA,z)=\sum_{(n,P(z))=1}a(n)$. Let $g$ be multiplicative
with $0\le g(p)<1$ for $p\in\cP$, define $r(d)$ by $\sum_{d\mid n}a(n)=g(d)|\cA|+r(d)$, and put $V(z)=\prod_{p\in\cP,\,p<z}(1-g(p))$.
Fix $z>1$. Suppose that, for some $0<\eps\le1/74$,
\[
 \prod_{\substack{p\in\cP\setminus\mathcal Q\\ u\le p<z}}(1-g(p))^{-1}\le(1+\eps)\frac{\log z}{\log u}\qquad(1<u<z).
\]
Let $D\ge z$, $s=\log D/\log z$, $t=s/(1+\eps)$ and $R=\sum_{d\mid P(z),\,d<QD}|r(d)|$. Then
\[
 S(\cA,z)\le|\cA|V(z)F(t)+R,\qquad\text{and, if }D\ge z^2,\qquad S(\cA,z)\ge|\cA|V(z)f(t)-R,
\]
where $F(t)=2e^\gamma/t$ for $0<t\le3$, $f(t)=0$ for $0<t\le2$, and $F$ and $f$ are otherwise as in \cite[(8)]{BJS}.
\end{lemma}

\begin{lemma}\label{lem:shift}
Let $h$ be as in \cite[(7)]{BJS} and $1<K\le75/74$. Then $0\le F(s/K)-F(s)\le27(K-1)e^2h(s)$ for $s\ge1$, and
$0\le f(s)-f(s/K)\le27(K-1)e^2h(s)$ for $s\ge2$.
\end{lemma}

With $K=1+\eps$, Lemmas~\ref{lem:fixedsieve} and~\ref{lem:shift} give the two inequalities of \cite[Theorem~6]{BJS} for a single
density, with $27$ in place of $C_1(\eps)$ and $C_2(\eps)$ and with $\le$ and $\ge$ in place of $<$ and $>$. When $|\cA|V(z)>0$ they
hold strictly with any larger constants.

\begin{remark}\label{rem:inner}
Let $N=2^{642}$. The interval of \S\ref{sec:numerics} containing $\log N$ applies Lemma~\ref{lem:T} with $M=48$ and $\lambda=1/10$,
so that $z=N^{1/48}>10372$ and $s=3.0176\ldots$. The primes $239>103>29>23>19>17$ give a nonzero term of $T_6(D_s,z)$, in the notation before \cite[Lemma~11]{BJS}.
Along this term the induction reaches $T_1(Y,19)$ with $Y=D_s/(239\cdot103\cdot29\cdot23\cdot19)$, and uses the product bound on
$[u,19)$ with $u=Y^{1/3}=16.543\ldots$. That product is $16/15$, while $(75/74)\log19/\log u<1.0636$
(\texttt{v2/check\_v2\_numbers.py}).
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:fixedsieve}]
Put $K=1+\eps$. Let $p_1<\dots<p_k$ be the primes of $\cP\setminus\mathcal Q$ below $z$, $g_i=g(p_i)$,
$\rho(u)=\prod_{p\in\cP\setminus\mathcal Q,\,u\le p<z}(1-g(p))^{-1}$, $a_i=1/\rho(p_i)$ and $a_{k+1}=1$. Then $a_i=(1-g_i)a_{i+1}$, and
the hypothesis at $u=p_i$ gives $\log p_i\le Ka_i\log z$.

\emph{Weights.} Let $x_1,\dots,x_k$ be independent random variables, $x_i$ taking values in $[a_i,a_{i+1}]$ with density
$a_i/(g_ix^2)$ if $g_i>0$ (its integral is $1$), and $x_i=a_i$ if $g_i=0$. Put $\ell_i=Kx_i\log z$, so that $\ell_i\ge\log p_i$ and
$\ell_i$ is nondecreasing in $i$. For $d=p_{i_1}\cdots p_{i_m}$ with $i_1>\dots>i_m$, let $\lambda^+(d)=\mu(d)$ if
$\ell_{i_1}+\dots+\ell_{i_{j-1}}+3\ell_{i_j}<\log D$ for every odd $j\le m$, and $\lambda^+(d)=0$ otherwise. Define $\lambda^-$ in the
same way with even $j$, and put $\lambda^\pm(1)=1$. These are the weights of \cite[Theorem~9.3]{Nathanson} with $\ell_i$ in place of
$\log p_i$. If $\lambda^\pm(d)\ne0$ then $d<D$: if position $m$ is tested, because $\log d\le\sum_j\ell_{i_j}$; if position $m-1$ is
tested, because also $\ell_{i_m}\le\ell_{i_{m-1}}$; otherwise $d$ is a prime below $z\le D$.

\emph{Pointwise bounds.} For $v_1,\dots,v_k\in[0,1]$, expanding $\prod_i(1-v_i)$ and grouping the omitted divisors by their first
failed test gives
\[
 \sum_d\lambda^\pm(d)\prod_{p_i\mid d}v_i-\prod_{i\le k}(1-v_i)=\pm\sum v_{i_1}\cdots v_{i_m}\prod_{i<i_m}(1-v_i)=:\pm\Sigma^\pm(v),
\]
the sum running over the $i_1>\dots>i_m$ that pass every earlier test of the relevant parity and fail the test at position $m$. Let
$Q'$ be the product of the elements of $\mathcal Q$ below $z$. Taking $v_i=\mathbf 1_{p_i\mid n}$, multiplying by
$\mathbf 1_{(n,Q')=1}=\sum_{e\mid(n,Q')}\mu(e)$ and summing against $a(n)$ gives
\[
 S(\cA,z)\le|\cA|V(z)\Bigl(1+\frac{\Sigma^+(g)}{V_0}\Bigr)+R,\qquad S(\cA,z)\ge|\cA|V(z)\Bigl(1-\frac{\Sigma^-(g)}{V_0}\Bigr)-R,
\]
where $V_0=\prod_{i\le k}(1-g_i)$ and $\Sigma^\pm(g)$ has $v_i=g_i$. Indeed the products $ed$ are distinct divisors of $P(z)$ below
$QD$, with coefficients of modulus at most $1$. This holds for every value of the $x_i$, hence also with $\Sigma^\pm(g)$ replaced by its
expectation.

\emph{Expectation.} A term of $\Sigma^\pm(g)/V_0$ equals $g_{i_1}\cdots g_{i_m}\rho(p_{i_m})$ when the labels pass its tests. Since
$g_i\cdot a_i\,dx/(g_ix^2)=a_i\,dx/x^2\le dx/x$ for $x\ge a_i$, and $\rho(p_i)g_i\cdot a_i\,dx/(g_ix^2)=dx/x^2$, the expectation of
the term is at most the integral of $\prod_{j<m}dx_j/x_j\cdot dx_m/x_m^2$ over the box $\prod_j[a_{i_j},a_{i_j+1}]$, intersected with
the region where its tests hold with $x_j$ in place of $\ell_{i_j}$ and $t$ in place of $\log D$. Terms with some $g_{i_j}=0$ vanish. The
boxes of different terms are disjoint up to boundaries and lie in $1\ge x_1\ge\dots\ge x_m>0$. Hence the expected depth-$m$ part of
$\Sigma^\pm(g)/V_0$ is at most
\[
 I_m(t)=\int\prod_{j<m}\frac{dx_j}{x_j}\cdot\frac{dx_m}{x_m^2},
\]
taken over $1\ge x_1\ge\dots\ge x_m>0$ with $x_1+\dots+x_{j-1}+3x_j<t$ at the positions $j<m$ of the parity of $m$, and
$x_1+\dots+x_{m-1}+3x_m\ge t$.

\emph{The integrals.} First, $I_1(t)=\int_{(0,1]\cap[t/3,\infty)}dx/x^2=(3/t-1)_+$. For $m\ge2$, put $x_j=x_1y_{j-1}$ for $j\ge2$. The conditions on
the $y$ are those of depth $m-1$ with $t/x_1-1$ in place of $t$, and the last factor gives an extra $1/x_1$. Hence
\[
 I_m(t)=\int_0^cI_{m-1}\Bigl(\frac t{x}-1\Bigr)\frac{dx}{x^2}=\frac1t\int_{t/c}^\infty I_{m-1}(v-1)\,dv,
\]
with $c=\min(1,t/3)$ for odd $m$ and $c=1$ for even $m$. These are the recursions \cite[(15)--(17)]{BJS}, so $I_m=f_m$ for odd $m$ and
$t\ge1$, and for even $m$ and $t\ge2$. By \cite[Theorem~9.4]{Nathanson}, $1+\sum_{m\text{ odd}}f_m=F$ on $[1,\infty)$ and
$1-\sum_{m\ge2\text{ even}}f_m=f$ on $[2,\infty)$. This proves the upper bound for $t\ge1$ and the lower bound for $t\ge2$. For $0<t<1$,
$1+I_1(t)=3/t$ and $I_m(t)=(3/t)f_m(3)$ for odd $m\ge3$, so $1+\sum_{m\text{ odd}}I_m(t)=(3/t)F(3)=F(t)$. For $t<2$ the lower bound is
$S(\cA,z)\ge0\ge-R$, since $f(t)=0$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:shift}]
Put $c_0=2e^\gamma$ and let $\rho_D$ be Dickman's function. Both sides of $u(F(u)-f(u))=c_0\rho_D(u-1)$ equal $c_0$ on $[1,2]$, and for
$u\ge2$ their derivatives are $-(F-f)(u-1)$ and $-c_0\rho_D(u-2)/(u-1)$, so the identity holds for $u\ge1$. Each $f_m$ is nonincreasing
by \cite[(15)--(17)]{BJS}, so $F$ decreases and $f$ increases. For $u\ge2$, $uF'(u)=f(u-1)-F(u)$ and $uf'(u)=F(u-1)-f(u)$, so
$|uF'(u)|$ and $|uf'(u)|$ are at most $(F-f)(u-1)=c_0\rho_D(u-2)/(u-1)$. For $u<2$, $|uF'(u)|=c_0/u$ and $f'(u)=0$. Also
$\rho_D(v)\le1/\lfloor v\rfloor!$, since $v\rho_D(v)=\int_{v-1}^v\rho_D\le\rho_D(v-1)$ for $v\ge1$.

Each difference in the lemma is at most $\log K\le K-1$ times the supremum of $|u\phi'(u)|$ over $s/K\le u\le s$, with $\phi=F$ or $f$.
If $s\le3$, this supremum is at most $c_0K$, while $e^2h(s)\ge e^{-1}$ and $c_0Ke<10$. If $s\ge3$, then $u>2$. With $j=\lfloor u-2\rfloor$,
$s/(u-1)\le2K$ and $s<K(j+3)$, the ratio of $|u\phi'(u)|$ to $e^2h(s)=3e^{2-s}/s$ is at most
\[
 \frac{2Kc_0}{3}e^{3K-2}\frac{e^{Kj}}{j!}\le\frac{Kc_0}{3}e^{5K-2}<27,
\]
because $e^{Kj}/j!$ is largest at $j=2$ when $2<e^K<3$.
\end{proof}


\begin{thebibliography}{99}

\bibitem{Alpoge} L. Alp\"oge, note announcing a proof of the Riemann hypothesis and of the generalised Riemann hypothesis for
 Dirichlet $L$-functions, 20 November 2026, \url{https://alpo.ge/remark.pdf}.

\bibitem{BKK} J. Bayless, P. Kinlaw and D. Klyve, \emph{Sums over primitive sets with a fixed number of prime factors}, Math. Comp. \textbf{88}
 (2019), 3063--3077.

\bibitem{BMOR18} M. A. Bennett, G. Martin, K. O'Bryant and A. Rechnitzer, \emph{Explicit bounds for primes in arithmetic progressions},
 Illinois J. Math. \textbf{62} (2018), 427--532; arXiv:1802.00085.

\bibitem{BMOR21} M. A. Bennett, G. Martin, K. O'Bryant and A. Rechnitzer, \emph{Counting zeros of Dirichlet $L$-functions}, Math. Comp.
 \textbf{90} (2021), 1455--1482.

\bibitem{BJS} M. Bordignon, D. R. Johnston and V. Starichkova, \emph{An explicit version of Chen's theorem and the linear sieve}, Int. J. Number
 Theory \textbf{21} (2025), no.~10, 2497--2572; arXiv:2207.09452. Theorem, lemma, corollary, table and equation numbers here are those of
 arXiv v6.

\bibitem{BSGRH} M. Bordignon and V. Starichkova, \emph{An explicit version of Chen's theorem assuming the Generalized Riemann Hypothesis},
 Ramanujan J. \textbf{64} (2024), no.~4, 1213--1242; arXiv:2211.08844v1 (2022). Lemma and corollary numbers here are those of
 arXiv v1; we use Lemma~3.

\bibitem{Campbell} P. J. Campbell, \emph{A sharper explicit result for the sum of two almost primes}, arXiv:2608.09488v1 (2026).

\bibitem{Chen} J.-R. Chen, \emph{On the representation of a larger even integer as the sum of a prime and the product of at most two primes},
 Sci. Sinica \textbf{16} (1973), 157--176.

\bibitem{RQChen} R. Chen, \emph{A note on an explicit version of Chen's theorem}, Zenodo, 17 November 2026,
 \url{https://doi.org/10.5281/zenodo.24323781}.

\bibitem{Davenport} H. Davenport, \emph{Multiplicative Number Theory}, 3rd ed., Springer, 2000.

\bibitem{deMorais} G. de Morais, \emph{Goldbach-type sums $a + b = N$ with $\Omega(ab) \le 32$}, Zenodo deposit, doi:10.5281/zenodo.23456153 (2026); submitted, not peer reviewed.

\bibitem{Dusart} P. Dusart, \emph{Estimates of some functions over primes without R.H.}, arXiv:1002.0442 (2010); published as \emph{Explicit
 estimates of some functions over primes}, Ramanujan J. \textbf{45} (2018), 227--251. We cite the numbering of the arXiv version.

\bibitem{Erdos35} P. Erd\H{o}s, \emph{On the normal number of prime factors of $p - 1$ and some related problems concerning Euler's
 $\varphi$-function}, Quart. J. Math. \textbf{6} (1935), 205--213.

\bibitem{EHP} A.-M. Ernvall-Hyt\"onen and N. Paloj\"arvi, \emph{Explicit bound for the number of primes in arithmetic progressions assuming the
 generalized Riemann hypothesis}, Math. Comp. \textbf{91} (2022), no.~335, 1317--1365.

\bibitem{Fan} K. (S.) Fan, \emph{The Hardy--Ramanujan inequality for sifted sets and its applications}, arXiv:2508.06005v3 (2025).

\bibitem{FanRough} K. (S.) Fan, \emph{Numerically explicit estimates for the distribution of rough numbers}, J. Number Theory \textbf{260}
 (2024), 120--150.

\bibitem{FordHR} K. Ford, \emph{A Hardy--Ramanujan type inequality for shifted primes and sifted sets}, Lithuanian
 Math. J. \textbf{61} (2021), no.~3, 323--329; arXiv:2101.03440.

\bibitem{Greaves} G. Greaves, \emph{Sieves in Number Theory}, Springer-Verlag, Berlin, 2001.

\bibitem{GLLSY} Z. Guo, N. Z. Li, Z. Luo, Z. Shen and Z. Yan, \emph{An explicit threshold for $1+1.70$ in Goldbach's problem and a bound
 for all even integers}, preprint, Zenodo, 2 December 2026, \url{https://doi.org/10.5281/zenodo.24739367}.

\bibitem{HR} G. H. Hardy and S. Ramanujan, \emph{The normal number of prime factors of a number $n$}, Quart. J. Math. \textbf{48} (1917),
 76--92.

\bibitem{HW} G. H. Hardy and E. M. Wright, \emph{An Introduction to the Theory of Numbers}, 4th ed., Clarendon Press, Oxford, 1960.

\bibitem{HJ} S. Hathi and D. R. Johnston, \emph{On the sum of a prime and a square-free number with divisibility conditions}, J. Number Theory
 \textbf{256} (2024), 354--372.

\bibitem{c249} C. Huang (maintainer), \emph{Explicit Chen bounds: current research drafts} (GPT-generated drafts), GitHub repository
 \texttt{woznickiainslie141-dot/explicit-chen-c249}, commit 15368990 (7 October 2026), files \texttt{qrh/qrh\_chen\_51046.tex} and
 \texttt{grh/conditional\_chen\_grh\_bridge.tex}; \url{https://github.com/woznickiainslie141-dot/explicit-chen-c249/tree/15368990}.

\bibitem{Hubbard} S. Hubbard, \emph{A lower explicit threshold for Chen's theorem under GRH}, Hexagon preprint hexagon:2610.00560v4
 (2026); \url{https://hexagonmath.org/2610.00560v4}.

\bibitem{Johnston} D. R. Johnston, \emph{New explicit and asymptotic results in sieve theory}, PhD thesis, UNSW Canberra (UNSW Sydney),
 November 2025, doi:10.26190/unsworks/31766; abstract in Bull. Aust. Math. Soc. \textbf{113} (2026), no.~2, 372--374.

\bibitem{JS} D. R. Johnston and V. V. Starichkova, \emph{Some explicit results on the sum of a prime and an almost prime}, Acta Math. Hungar.
 \textbf{177} (2025), no.~1, 163--192; arXiv:2208.01229v3. Theorem, lemma, equation and page references here use arXiv v3.

\bibitem{Landau} E. Landau, \emph{Handbuch der Lehre von der Verteilung der Primzahlen}, 2 vols., Teubner, Leipzig, 1909.

\bibitem{LiShen} N. Z. Li and Z. Shen (Our Proof Project), \emph{The global $1+2$ Goldbach conjecture}, preprint, Zenodo, 27 November 2026,
 \url{https://doi.org/10.5281/zenodo.24603388}; repository \texttt{Our-Proof/The-global-1-plus-2-Goldbach-conjecture}, commit 15f148ac
 (28 November 2026), accessed 28 November 2026.

\bibitem{LiShenB} N. Z. Li and Z. Shen, \emph{Improved sieve for the finite range of the $1+2$ Goldbach problem}, arXiv:2612.02559v1
 (2026).

\bibitem{Lichtman} J. D. Lichtman, \emph{Almost primes and the Banks--Martin conjecture}, J. Number Theory \textbf{211} (2020), 513--529;
 arXiv:1909.00804 (numbering of arXiv v2).

\bibitem{Liu} Y. Liu, \emph{Chen's theorem for every even integer under GRH}, Hexagon preprint hexagon:2612.00047v1, 1 December 2026,
 \url{https://hexagonmath.org/2612.00047v1}.

\bibitem{LN} D. Loebenberger and M. N\"usken, \emph{Coarse-grained integers -- smooth? rough? both!}, arXiv:1003.2165
 (2010, revised 2012).

\bibitem{LuoSong} Z. Luo, X. Song and Contributors from Million Youth's Goldbach Organization, \emph{A Lean 4 Formalization of the
 $1+2$ Problem under Dirichlet GRH for $N \ge 4 \times 10^{18}$}, preprint, Zenodo, 30 November 2026,
 \url{https://doi.org/10.5281/zenodo.24667774}.

\bibitem{Mathar} R. J. Mathar, \emph{Series of reciprocal powers of $k$-almost primes}, arXiv:0803.0900 (2008).

\bibitem{MV} H. L. Montgomery and R. C. Vaughan, \emph{The large sieve}, Mathematika \textbf{20} (1973), 119--134.

\bibitem{Nathanson} M. B. Nathanson, \emph{Additive Number Theory: The Classical Bases}, Springer, 1996.

\bibitem{OSHP} T. Oliveira e Silva, S. Herzog and S. Pardi, \emph{Empirical verification of the even Goldbach conjecture and computation of
 prime gaps up to $4 \cdot 10^{18}$}, Math. Comp. \textbf{83} (2014), 2033--2060.

\bibitem{QRH} OpenAI, \emph{The Quasi-Riemann Hypothesis: A Zero-Free Half-Plane $\operatorname{Re} s > 7/8$}, preprint (30 September 2026; fixed revision adc7f124 of the repository
 \texttt{openai/math} on GitHub).

\bibitem{PT} D. Platt and T. Trudgian, \emph{Zeros of quadratic Dirichlet $L$-functions}, arXiv:2610.29018 (2026).

\bibitem{Pollack} P. Pollack, \emph{A generalization of the Hardy--Ramanujan inequality and applications}, J. Number Theory \textbf{210}
 (2020), 171--182.

\bibitem{Rankin} R. A. Rankin, \emph{The difference between consecutive prime numbers}, J. London Math. Soc. \textbf{13} (1938), 242--247.

\bibitem{Renyi} A. R\'enyi, \emph{On the representation of an even number as the sum of a single prime and single almost-prime number},
 Izv. Akad. Nauk SSSR Ser. Mat. \textbf{12} (1948), no.~1, 57--78 (in Russian).

\bibitem{Visio} Visio-Vanitas (GitHub account), \emph{buchstab-switching}, GitHub repository
 \texttt{Visio-Vanitas/buchstab-switching}, commit 5c5630d5 (26 November 2026), files \texttt{README.md} and
 \texttt{notes/proof-map.md}; \url{https://github.com/Visio-Vanitas/buchstab-switching/tree/5c5630d5}, accessed 27 November 2026.

\bibitem{Yamada} T. Yamada, \emph{Explicit improvements of the Brun--Titchmarsh theorem for arbitrary intervals}, arXiv:2312.16090 (2023).

\bibitem{Yu} Y. Yu, \emph{Chen's theorem for every even $N \ge 4$ via a deterministic recursion on integer moduli}, preprint, Zenodo,
 version~1.2, 29 November 2026, \url{https://doi.org/10.5281/zenodo.24658308}.

\end{thebibliography}
\end{document}